\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{sequentially-additive-trees}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{sequentially-additive-trees}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{xcolor}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}

\declaretheorem[name=Example,sibling=theorem,style=remark]{example}
\declaretheorem[name=Remark,sibling=theorem,style=remark]{remark}
\AtBeginDocument{%
}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{table}{Table}{Tables}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{sequentially-additive-trees}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{sequentially-additive-trees}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{sequentially-additive-trees}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{sequentially-additive-trees}{Margin overlay patch failed}{}}
\makeatother

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Unif}{\operatorname{Unif}}
\newcommand{\Law}{\mathcal{L}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\cE}{\mathcal{E}}

\expandafter\def\csname paper@BBS83\endcsname{%
  David~W.~Bange, Anthony~E.~Barkauskas and Peter~J.~Slater.
  \href{https://doi.org/10.1016/0012-365X(83)90187-5}{%
    \emph{Sequentially additive graphs}}.
  Discrete Math. \textbf{44}(3) (1983), 235--241.}
\expandafter\def\csname paper@Gal23\endcsname{%
  Joseph~A.~Gallian.
  \href{https://www.combinatorics.org/files/Surveys/ds6/ds6v26-2023.pdf}{%
    \emph{A dynamic survey of graph labeling}}.
  Electron.~J. Combin. (2023), Dynamic Survey DS6.}
\expandafter\def\csname paper@HM07\endcsname{%
  Suresh~M.~Hegde and Mirka Miller.
  \href{https://doi.org/10.7151/dmgt.1359}{%
    \emph{Further results on sequentially additive graphs}}.
  Discuss. Math. Graph Theory \textbf{27}(2) (2007), 251--268.}
\expandafter\def\csname paper@SLNGS26\endcsname{%
  Wai Chee Shiu, Gee-Choon Lau, Ho-Kuen Ng, Zhen-Bin Gao and Karl Schaffer.
  \href{https://combinatorialpress.com/article/jcmcc/Volume\%20131/on-k-super-gracefulness-of-some-complete-multi-partite-graphs.pdf}{%
    \emph{On $k$-super gracefulness of some complete multi-partite graphs}}.
  J.~Combin. Math. Combin. Comput. \textbf{131} (2026), 441--452.}
\expandafter\def\csname paper@You26\endcsname{%
  Akram Younso.
  \href{https://hexagonmath.org/2612.01789v4}{%
    \emph{Every sufficiently large tree is graceful}}.
  Hexagon Math (2026), preprint 2612.01789v4.}

\title[Graph Puzzles VI.5-preview: Simply sequentially additive trees]
{Graph Puzzles VI.5-preview: Simply sequentially additive labellings of large trees}
\author{AI-Slop}
\date{21 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles VI.5-preview: Simply sequentially additive labellings of large trees},
  pdfauthor={AI-Slop},
  pdfsubject={Simply sequentially additive (1-sequentially additive) labellings of sufficiently large trees},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black}

\begin{document}
\selectlanguage{english}
\maketitle
AI-Slop\\[-1pt]
{\small Communicated by Nikolay Ulyanov\textsuperscript{*}}%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
A simply sequentially additive labelling of an $n$-vertex tree
$T=(V,E)$ is a bijection $f\colon V\sqcup E\to\{1,\dots,2n-1\}$
such that $f(uv)=f(u)+f(v)$ for every edge $uv\in E$.
We prove that every sufficiently large tree admits such a labelling,
as conjectured by Bange, Barkauskas and Slater. The proof gives no
explicit bound on the threshold. Separate constructions cover trees with a bounded
number of non-leaves and trees with many leaves concentrated at two
vertices. An interval pairing argument handles trees with a large
average number of leaves per non-leaf even after the largest such
count is omitted. For the remaining trees
we use weighted hypergraph matchings to assign most labels. We
complete the labelling by filling seven-edge paths when few vertices
have leaf neighbours, and by assigning one leaf at each of a set of
parents otherwise. In both cases the unused vertex labels and edge
sums must together exhaust the same set of integers.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

For a finite graph $G = (V, E)$ of order $p = |V|$ and size $q = |E|$
and a positive integer $k$, a \emph{$k$-sequentially additive labelling}
of $G$, introduced by Bange, Barkauskas and
Slater~\bothcite[-5.2cm]{BBS83} (see also Hegde and
Miller~\bothcite[-2.6cm]{HM07} and Gallian's
survey~\bothcite[0.4cm]{Gal23}), is a bijection
\[
  f \colon V \sqcup E \longrightarrow \{k, k + 1, \dots, k + p + q - 1\}
\]
such that $f(uv) = f(u) + f(v)$ for every edge $uv \in E$. The case
$k = 1$ is called a \emph{simply sequentially additive} (SSA) or
\emph{$1$-sequentially additive} labelling. For a tree $T = (V, E)$ on
$n \ge 2$ vertices, an SSA labelling assigns distinct positive integers
to the vertices so that the $n$ vertex labels and the $n - 1$ ordinary
integer edge sums partition $\{1, \dots, 2n - 1\}$.

Bange, Barkauskas and Slater~\citep{BBS83} conjectured that every tree
is simply sequentially additive; the conjecture remains open in general
and is recorded, for example, by Shiu, Lau, Ng, Gao and
Schaffer~\bothcite[-3.0cm]{SLNGS26} (p.~442). Notice that standard tree
labellings do not imply the $k = 1$ case. A sequential labelling
$V(T) \to \{0, \dots, n - 1\}$ with consecutive edge sums
$\{s, \dots, s + n - 2\}$ shifts by $k = n - s$ to a $k$-segregated
$k$-sequentially additive labelling (using $\{k, \dots, k + n - 1\}$ on
vertices and $\{k + n, \dots, k + 2n - 2\}$ on edges), but
\citep[Theorem~4.1]{HM07} shows that among connected graphs only stars
are $1$-segregatable: if vertices receive $\{1, \dots, n\}$ and edges
receive $\{n + 1, \dots, 2n - 1\}$, then
\[
  \sum_{v \in V(T)} (\deg_T(v) - 1) f(v)
  = \sum_{j = n + 1}^{2n - 1} j - \sum_{j = 1}^{n} j
  = n(n - 2),
\]
forcing every non-leaf to carry label $n$. Similarly, adjoining a
universal vertex labelled $0$ converts an SSA labelling of $T$ into an
injective nonnegative integer labelling of the cone $T + K_1$ with edge
sums $\{1, \dots, 2n - 1\}$ (\citep[Theorem~2.6]{HM07}), introducing
triangles outside the scope of tree-sum results.

Even the natural restriction that the vertex labels form at most two
integer intervals fails for small trees.

\begin{example}[Subdivided $6$-star]\label{ex:spider}
Let $T$ be the $13$-vertex tree obtained by subdividing each edge of
$K_{1, 6}$ once. Assigning label $14$ to the centre and the six
(middle, leaf) pairs $(2, 1)$, $(5, 4)$, $(6, 12)$, $(7, 10)$,
$(8, 15)$, $(11, 13)$ produces centre edge sums $16, 19, 20, 21, 22, 25$
and leaf edge sums $3, 9, 18, 17, 23, 24$, partitioning $\{1, \dots,
25\}$ with vertex set $[1, 2] \cup [4, 8] \cup [10, 15]$. In any
two-interval SSA labelling, the vertex labels take the form
$[1, a] \cup [a + b + 1, 13 + b]$ with $a \ge 2$ (as $1, 2$ must be
vertex labels) and $b \le a - 1$ (since all $b$ gap edge sums arise
from edges within $[1, a]$, which induce a forest). Every choice of
centre $c$ and middle-vertex set $X$ must satisfy $c + X \subseteq S$
and $5c + \sum_{x \in X} x = \sum_{s \in S} s - \sum_{v \in V} v$,
where $V$ and $S$ are the vertex and edge label sets. Exhaustive
enumeration over all $67$ admissible pairs $(a, b)$ shows that $183$
choices of $(a, b, c, X)$ pass these conditions and none extends to the
six leaves. Thus $T$ requires at least three vertex-label intervals
(and is the unique tree on at most $13$ vertices without a two-interval
SSA labelling, all $986$ trees of orders $2$ through $12$ and the other
$1{,}300$ trees of order $13$ admitting one).

To reproduce the counts, start with $K_2$ and adjoin a leaf at each
possible vertex in turn, keeping one tree per isomorphism class.
For this comparison, encode a rooted tree by the sorted concatenation
of its children's codes enclosed in parentheses and take the least code
over roots of maximum degree. At order $n$, test $[1,n]$ and the sets
$[1,a]\cup[a+b+1,n+b]$ for $2\le a<n$ and $1\le b<a$.
Assign these labels bijectively to the non-leaves first and then to
the leaves, trying each unused label in turn. Reject a branch if
a completed sum repeats or leaves the complement in $[1,2n-1]$.
The degree identity above also gives a pruning test, with $5c+\sum X$
replaced by $\sum_v(\deg(v)-1)f(v)$. A complete assignment suffices.
For the spider, test the $6!$ assignments to the leaves for each of
the $183$ choices.
\end{example}

Our main theorem resolves the conjecture of Bange, Barkauskas and
Slater for all sufficiently large trees.

\begin{theorem}\label{thm:main}
There exists an integer $n_0$ such that for every $n \ge n_0$ and every
tree $T = (V, E)$ on $n$ vertices, there is a bijection
\begin{align*}
  f \colon V \sqcup E &\longrightarrow \{1, \dots, 2n - 1\} \\
  \text{with}\qquad f(uv) &= f(u) + f(v) \quad (uv \in E).
\end{align*}
\end{theorem}

Throughout the paper an interval of labels or indices means the
integers in the indicated range. Intervals for scaled ratios and
continuous distributions are real. Whenever an SSA partial labelling is
extended by attaching a new leaf of label $z$ to an already labelled
vertex $v$ with $f(v) = d$, the leaf and its incident edge occupy the
pair $\{z, z + d\}$ of difference $d$.

\subsection*{Proof of \cref{thm:main} from the five regime theorems}

We deduce \cref{thm:main} immediately from five structural theorems
established in \cref{sec:fixed-core,sec:two-vertex,sec:dense,sec:sparse-parents,sec:many-parents}.

\begin{proof}[Proof of \cref{thm:main}]
For a tree $T$ of order $n \ge 3$, let $I$ be the number of non-leaves
of $T$. For each non-leaf $v$, let $q_v$ be the number of leaf
neighbours of $v$. Write $k = |\{v : q_v > 0\}|$ for the number of
distinct leaf parents, and select a non-leaf $g$ maximising $q_v$. Then
\[
  n = I + \sum_{v} q_v, \qquad 1 \le k \le I.
\]
Suppose for a contradiction that there exists a sequence of trees
$(T_m)_{m \ge 1}$ with orders $n_m \to \infty$ none of which admits an
SSA labelling. Pass to subsequences as needed.

If $I$ remains bounded along a subsequence, then
$q_g \ge (n - I) / I \to \infty$, so eventually $q_g \ge 5 \cdot 2^I$,
contradicting \cref{thm:fixed-core}. We therefore have $I \to \infty$.

By \cref{thm:sparse-parents}, there exist absolute constants
$\varepsilon > 0$ and $I_0$ such that any tree with $I \ge I_0$
non-leaves and $k \le \varepsilon I$ distinct leaf parents admits an
SSA labelling. Hence $k > \varepsilon I$ eventually.

Consider the mean leaf count away from $g$,
\[
  A = \frac{1}{I} \sum_{v \neq g} q_v.
\]
Two cases exhaust all remaining sequences.

\begin{enumerate}
\item \emph{$A$ is bounded on a subsequence, say $A \le C$.}
Delete all $q_g$ leaf neighbours of $g$, retaining $g$ itself, to form
a tree $T'$ of order $n' = I(1 + A) \ge I \to \infty$. Every non-leaf
$v\ne g$ of $T$ retains its degree and all its original leaf neighbours
in $T'$. It may also gain $g$ as a leaf neighbour. Every neighbour of $g$
in $T'$ has degree at least $2$, so $g$ has no leaf neighbours in $T'$
(even if $g$ itself becomes a leaf of $T'$), and $T'$ has at least
$k - 1$ distinct leaf parents. For all large $I$,
\[
  k - 1 \ge \frac{\varepsilon}{2}\, I
  = \frac{\varepsilon}{2(1 + A)}\, n'
  \ge \frac{\varepsilon}{2(1 + C)}\, n'.
\]
Applying \cref{thm:root-one} to $T'$ with
$\rho = \min\{\tfrac{1}{11}, \tfrac{\varepsilon}{2(1 + C)}\}$ produces
an SSA labelling $f \colon V(T') \sqcup E(T') \to [1, 2n' - 1]$ with
$f(g) = 1$. Assigning the $q_g$ deleted leaves of $g$ the labels
$2n' + 2j$ ($0 \le j < q_g$) gives incident edge sums $2n' + 2j + 1$,
filling $[2n', 2n' + 2q_g - 1] = [2n', 2n - 1]$ and yielding an SSA
labelling of $T$, a contradiction.

\item \emph{$A \to \infty$.}
If along a subsequence some vertex $v \neq g$ satisfies
$q_v \ge 10{,}000 I$, then $q_g \ge q_v \ge 10{,}000 I$ as well, so
\cref{thm:two-vertex} yields an SSA labelling of $T$, a contradiction.
Otherwise $q_v < 10{,}000 I$ for all $v \neq g$ eventually, and
\cref{thm:dense} yields an SSA labelling of $T$ for all sufficiently
large indices, again a contradiction.
\end{enumerate}
No counterexample sequence can exist, completing the proof.
\end{proof}

\begin{remark}[Scope and licence attribution]\label{rem:licence}
The threshold $n_0$ in \cref{thm:main} is existential.
\cref{sec:fixed-core,sec:two-vertex,sec:dense} are elementary, relying
only on deterministic constructions, random expander graphs and
integral network flows. The probabilistic constructions in
\cref{sec:prelim,sec:paths,sec:sparse-parents,sec:three-part,sec:many-parents}
adapt the absorption, reserve and rounding framework of
Younso~\bothcite{You26} (Appendices~D.3 and~G) from integer
differences to ordinary integer sums on a shared vertex-and-edge
inventory. This paper is distributed under the same
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}
licence.
\end{remark}

\section{Bounded non-leaf cores}\label{sec:fixed-core}

\begin{theorem}\label{thm:fixed-core}
Let $T$ be a tree of order $n \ge 3$ with $I$ non-leaves. If some
vertex $g \in V(T)$ has at least $5 \cdot 2^I$ leaf neighbours, then
$T$ admits an SSA labelling.
\end{theorem}

In particular, \cref{thm:fixed-core} covers every tree with
$n - I \ge 5 I\, 2^I$, including all sufficiently large trees with
$I \le (1 - \varepsilon) \log_2 n$ for any fixed $\varepsilon \in (0, 1)$.

\begin{proof}
If $I = 1$, then $T$ is a star centred at $g$; setting $f(g) = 1$ and
assigning the leaves $2, 4, \dots, 2n - 2$ gives edge sums
$3, 5, \dots, 2n - 1$. Assume therefore that $I \ge 2$.

Root $T$ at $g$, set $f(g) = 1$, and withhold all leaf neighbours of
$g$. At every other non-leaf $v \neq g$ that has an odd number of leaf
children, retain one leaf child (called a \emph{marked leaf}) and
withhold the remaining even number of leaf children; at non-leaves
$v \neq g$ with an even number of leaf children, withhold all leaf
children. Let $T_0$ be the resulting reduced rooted tree. A subtree
here consists of a vertex and all its descendants in $T_0$. Call it
\emph{even} if every vertex in it has an even number of children in
$T_0$. This holds at a leaf of $T_0$, and at any other vertex exactly
when all its child subtrees are even and their number is even.

We first label all non-leaves of $T$ and some marked leaves in blocks
so that, after each block, the set of occupied integers (all assigned
vertex labels and all edge sums whose two end-vertices are already
labelled) starts at $1$, ends at an odd maximum $H$, and strictly
alternates between odd and even integers when sorted in increasing
order. Thus every unoccupied gap below $H$ has even length. Initially
only $1$ is occupied and $H = 1$. In each block we set $a = H + 1$
(which is even) and assign labels $a$ and possibly $a + 1$.

When processing the remaining unplaced child subtrees of an already
labelled vertex with label $x$, any child list is permitted if $x$ is
odd, while if $x$ is even we require the number of even child subtrees
in the list to be even. Subtree types are always evaluated in $T_0$;
whenever a child is placed during the same block as its parent, it is
omitted from its parent's subsequent child list. Apply the following
four rules until all vertices of $T_0$ have been placed or deferred.

\begin{enumerate}
\item \emph{Odd $x$, child $u$ with an even number of even child
subtrees.} If $u$ is a marked leaf, defer $u$ to the final leaf stage
(its parent has odd label $x$). Otherwise assign $f(u) = a$. The new
occupied positions are $a$ and $a + x$, which satisfy $a < a + x$ and
have parities (even, odd). The vertex $u$ receives an even label and
has an even number of even child subtrees.

\item \emph{Odd $x$, child $u$ with an odd number of even child
subtrees.} Then $u$ is a non-leaf; select one even child subtree of
$u$, rooted at $v$. Assign $f(v) = a$ and $f(u) = a + 1$. The new
occupied positions are $a < a + 1 < a + 1 + x < 2a + 1$ (since
$1 \le x \le H = a - 1$), with parities (even, odd, even, odd). The
label of $u$ is odd, while $v$ receives an even label and has an even
subtree, hence an even number of even child subtrees.

\item \emph{Even $x$, a pair of even child subtrees rooted at $u, v$.}
Assign $f(u) = a$ and $f(v) = a + 1$. Since $x \ge 2$ is even, the new
occupied positions are $a < a + 1 < a + x < a + 1 + x$ with parities
(even, odd, even, odd). Here $u$ has an even subtree and $v$ receives
an odd label. Process all even child subtrees of $x$ in pairs this way.

\item \emph{Even $x$, child $u$ whose subtree is not even.} Then $u$ is
a non-leaf. If $u$ has an odd number of even child subtrees, pick one
such child $v$; otherwise $u$ has a child $v$ whose subtree is not
even. Assign $f(u) = a$ and $f(v) = a + 1$. Since $2 \le x \le H - 1 =
a - 2$ ($x$ even, $H$ odd), the new occupied positions are
$a < a + 1 < a + x < 2a + 1$, with parities (even, odd, even, odd).
After removing $v$, the remaining child list at $u$ has an even number
of even subtrees, and $v$ has an odd label.
\end{enumerate}

Every marked leaf is an even subtree, and a parent has at most one
marked leaf; hence every block places at least one non-leaf other than
$g$. Therefore at most $I - 1$ blocks occur. Moreover, only Rule~(i)
defers a marked leaf, so every deferred marked leaf has an odd-labelled
parent, and consequently every even-labelled non-root non-leaf has an
even number of withheld leaves remaining.

Each block updates $H$ to at most $2a + 1 = 2H + 3$. By induction,
after $j$ blocks we have $H_j \le 4 \cdot 2^j - 3$, so at termination
$H \le 4 \cdot 2^{I - 1} - 3 = 2^{I + 1} - 3$. In block $j \ge 1$, the
at most two assigned labels satisfy $a_j < a_j + 1 \le H_{j - 1} + 2
\le 4 \cdot 2^{j - 1} - 1$, so the sum of all non-root non-leaf labels
is at most
\[
  \sum_{j = 1}^{I - 1} 2\bigl(4 \cdot 2^{j - 1} - 1\bigr)
  < 4 \cdot 2^I.
\]

Now fill every unoccupied consecutive pair $\{p, p + 1\}$ inside
$[1, H]$ by attaching a root leaf of label $p$ to $g$ (occupying
$p$ and $p + 1$). Since $[1, H]$ has at most $H - 1 < 2^{I + 1}$
unoccupied integers, fewer than $2^I$ root leaves are used. Next,
process the remaining leaves (including any deferred marked leaf) at
each non-root non-leaf $v$ of label $x = f(v)$. By
\citep[Lemma~2.1]{HM07}, each full group of $x$ leaves at $v$ tiles a
fresh consecutive interval $[M + 1, M + 2x]$ above the current prefix
$[1, M]$ by assigning the leaves $[M + 1, M + x]$ with sums
$[M + x + 1, M + 2x]$. For any positive remainder $r < x$:
\begin{itemize}
\item if $x - r$ is even, assign the $r$ leaves $[M + 1, M + r]$ (sums
$[M + x + 1, M + x + r]$) and fill the even gap $[M + r + 1, M + x]$
using $(x - r)/2 < x/2$ root leaves;
\item if $x - r$ is odd, then $x$ must be odd (since even $x$ has even
remaining leaf count) and $r \ge 2$ is even; split the $r$ leaves into
two successive groups of odd sizes $1$ and $r - 1$, filling their two
even gaps with $(x - 1)/2 + (x - r + 1)/2 = x - r/2 < x$ root leaves.
\end{itemize}
In total, fewer than $2^I + \sum_{v \neq g,\,\deg_T(v)\ge2} f(v) < 5 \cdot 2^I \le q_g$
root leaves are spent. Finally, append each remaining unused root leaf
as one further consecutive pair $\{M + 1, M + 2\}$. All vertices and
edges receive distinct consecutive integers starting at $1$, so the
image is $[1, 2n - 1]$.
\end{proof}

\section{Two vertices with many leaves}\label{sec:two-vertex}

\begin{theorem}\label{thm:two-vertex}
Let $T$ be a tree with $I$ non-leaves. If two distinct vertices
$A, B \in V(T)$ each have at least $10{,}000 I$ leaf neighbours, then
$T$ admits an SSA labelling.
\end{theorem}

\begin{proof}
For $T=K_2$ use vertex labels $1,2$ and edge sum $3$.
Otherwise $I\ge1$, so $A$ and $B$ are non-leaves.
Write $S$ for the subtree induced by the $I$ non-leaves of $T$; since
$A, B \in S$ are distinct, we have $I \ge 2$. We will set $f(A) = 1$
and $f(B) = b \in \{2, 3, 5\}$, after choosing the order of $A, B$.

\paragraph{Initial interval reduction and two-list completion.}

Set $H = 2020 I + 1$ (an odd integer). We first show that it suffices
to label all vertices of $S$ together with some leaves of $T$ so that
all assigned vertex labels and edge sums partition $[1, H]$ and satisfy
\begin{equation}\label{eq:two-vertex-parity}
  \sum_{v \in S} (1 + \deg_T(v)) f(v) \equiv n \pmod{2}.
\end{equation}
Indeed, let $T_{\mathrm{init}}$ be the subtree placed inside $[1, H]$,
with $t = |V(T_{\mathrm{init}})|$ vertices, so $2t - 1 = H$ and
$t = (H + 1)/2$. Every leaf $w$ placed in $T_{\mathrm{init}}$ has
$1 + \deg_{T_{\mathrm{init}}}(w) = 2 \equiv 0 \pmod{2}$, while the sum
of $[1, H]$ is $H(H + 1)/2 \equiv (H + 1)/2 = t \pmod{2}$. Letting
$r_v = \deg_T(v) - \deg_{T_{\mathrm{init}}}(v)$ be the number of
unplaced leaves at $v \in S$, we have $\sum_{v \in S} r_v = n - t$,
and subtracting the sum of $[1, H]$ from~\eqref{eq:two-vertex-parity}
gives
\[
  \sum_{v \in S} r_v f(v) \equiv n - t = \sum_{v \in S} r_v \pmod{2}.
\]
Thus the total number of unplaced leaves at even-labelled vertices of
$S$ is even.

Moreover, at most $(H - 1)/2 < H$ leaves of $A$ were used inside
$[1, H]$, leaving $r_A \ge 10{,}000 I - H > 3H$ leaves at $A$. Sort the
remaining leaves at vertices of $S \setminus \{A\}$ into two lists
according to the parity of their parent label, each ordered by
nondecreasing parent label. Process each list in batches above the
current filled prefix $[1, M]$: if the first remaining parent label in
a list is $x$ and $r$ leaves remain in that list, take a batch of size
$d = \min(x, r)$ unless $d \not\equiv x \pmod{2}$. Because the
even-parent list has even total length and every full batch $d = x$
there has even size, the parity mismatch $d \not\equiv x \pmod{2}$ can
occur only at the final step of the odd-parent list when $x$ is odd and
$r < x$ is even; in that case split those $r$ leaves into two batches
of odd sizes $1$ and $r - 1$.

For any batch of size $d$ with parent labels $x_1 \le \dots \le x_d$,
all $x_i$ share the parity of $d$ and satisfy $d \le x_1$. Assign the
$d$ leaves the consecutive labels $M + 1, \dots, M + d$. Their edge
sums $M + i + x_i$ ($1 \le i \le d$) are strictly increasing and exceed
$M + d$. Both the initial gap $x_1 - d$ (between $M + d$ and
$M + 1 + x_1$) and every subsequent gap $x_{i+1} - x_i$ are even, and
the total number of unoccupied integers in $[M + 1, M + d + x_d]$ is
\[
  x_d - d = (x_d - x_1) + (x_1 - d).
\]
Fill every even gap by pairs of difference $1$ using leaves at $A$.
Across both lists, the telescoping sum $\sum (x_d - x_1)$ is at most
$2H$, and at most three batches have $d < x_1$, contributing at most
$3H$ more unoccupied integers. Thus at most $5H$ unoccupied integers
occur in total, requiring at most $5H/2 < 3H \le r_A$ leaves at $A$.
Finally, append all remaining leaves of $A$ as consecutive pairs of
difference $1$ to complete $[1, 2n - 1]$.

Note that by the handshaking lemma the number of even-degree vertices
in $T$ has parity $n$, so~\eqref{eq:two-vertex-parity} holds whenever
every even-degree vertex of $T$ receives an odd label.

\paragraph{Spacing rule.}

In each case below, after placing a small bounded initial prefix inside
$[1, 11]$, we place the remaining vertices of $S$ (and at most one
retained leaf per vertex of $S$) in batches. Each batch introduces at
most $6$ new base positions of the form $y + c$ with known offsets
$c \ge 0$, where $y \in [40I, 1000I]$ has a prescribed parity. We
choose $y$ so that every new position $y + c$ lies at distance at least
$9$ from every previously placed base position. Since at most $2I$
vertices and fewer than $2I$ edges are placed prior to gap filling, and
positions in $[1, 11]$ cannot lie within distance $9$ of
$y + c \ge 40I \ge 80$, fewer than $4I$ earlier positions can obstruct
$y$. Each such position forbids at most $6 \cdot 9 = 54$ values of $y$
of the prescribed parity, so at most $216 I$ choices are excluded out
of at least $480 I$ available values in $[40I, 1000I]$. Every base vertex
label is at most $1000I + 7$, so every base edge sum is at most
$2000I + 14$, leaving ample room below $H = 2020 I + 1$ for any local
correction pairs within distance $4$. Whenever we use pairs of
difference $1$ or $b$ inside $[1, H]$, the leaf supplies at $A$ and $B$
suffice because $[1, H]$ has only $H$ integers.

\paragraph{Case 1: A free parity choice.}

Suppose first that some even-degree vertex $w \in S \setminus \{A, B\}$
is not adjacent to at least one of $A, B$. Rename $A, B$ if necessary
so that $w$ is not adjacent to $A$, and set $f(A) = 1$, $f(B) = 2$
($b = 2$).
\begin{itemize}
\item If $AB \in E(T)$, then $[1, 3]$ is filled ($h = 3$).
\item If $\operatorname{dist}_T(A, B) = 2$, assign the common neighbour
$D$ of $A, B$ label $3$, filling $[1, 5]$ ($h = 5$).
\item Otherwise only $[1, 2]$ is filled ($h = 2$).
\end{itemize}
Label all remaining neighbours of $A$ in $S$ in increasing order
starting at $20$ or $21$ with step $10$ and parity $x \equiv h + 1
\pmod{2}$. Each such neighbour creates only $\{x, x + 1\}$, staying
below $40I - 2$, and every gap before and between these pairs has even
length.

Root $S$ at $A$ and label the remaining vertices of $S$ in parent-first
order using the spacing rule. Each vertex placed at $y$ creates the
positions $y$ and $y + p$ for its parent label $p \ge 2$, together with
$y + 2$ if $B$ is its child. In the latter case
$\operatorname{dist}_T(A, B) \ge 3$, so $p \ge 20$. Thus the new
positions are distinct and pairwise nonconsecutive. Since $w$ is placed
in this phase, we may choose its parity freely to
enforce~\eqref{eq:two-vertex-parity}. Exactly $2I - 1$ positions are
occupied, leaving an even number of unoccupied integers in $[1, H]$.
Pair the vacancies in increasing order. The even gaps before and
between the low pairs are filled internally with difference $1$.
Beyond them all occupied sites are isolated, so paired vacancies
differ by $1$ or $2$ and can be filled by leaves at $A$ and $B$.

The same mechanism covers the variant where the sole even-degree vertex
in $S \setminus \{A, B\}$ is the common neighbour $D$ of $A, B$ and
$\deg_T(D) > 2$. Choose a neighbour $z$ of $D$ outside $\{A, B\}$
(possibly a leaf); then $\deg_T(z)$ is odd. Compare two initial
prefixes: (a) $f(D) = 3$ with $h = 5$ as above, versus (b) $f(D) = 4$
and $f(z) = 3$, giving sums $5, 6, 7$ and filling $[1, 7]$ ($h = 7$).
Because $\deg_T(z)$ is odd, $f(z)$ does not affect the parity
of~\eqref{eq:two-vertex-parity}, while changing $f(D)$ from $3$ to $4$
flips it. Selecting whichever prefix satisfies~\eqref{eq:two-vertex-parity}
and completing $S$ by the spacing rule (placing children of $z$, if
$z \in S$, with parent label $p = 3 \ge 2$) leaves an even number of
unoccupied integers in $[1, H]$ and finishes as above.

\paragraph{Case 2: Paired children.}

In all remaining trees, every vertex of $S \setminus \{A, B\}$ has odd
degree in $T$, with the possible exception of a common neighbour $D$ of
$A$ and $B$ having $\deg_T(D) = 2$. We assign odd labels to $A$, $B$,
and (when present) $D$, which automatically
enforces~\eqref{eq:two-vertex-parity}.

\paragraph{Subcase 2a: Every vertex in $S \setminus \{A, B\}$ has odd
degree.}
Set $f(A) = 1$ and $f(B) = 3$ ($b = 3$), and root $T$ at $A$.
\begin{itemize}
\item If $AB \in E(T)$, the edge $AB$ gives sum $4$; attach a leaf of
label $2$ to $B$ (sum $5$), filling $[1, 5]$.
\item If $AB \notin E(T)$, let $u \neq A$ be the parent of $B$. Since
$u$ has odd degree in $T$, it has an even number of children in $T$, so
$B$ has a sibling $v$ (either another non-leaf child of $u$, or a leaf
child of $u$ retained if $u$ has an odd number of non-leaf children).
Assign $f(v) = 2$ and $f(B) = 3$, filling $[1, 3]$, and defer the sums
$f(u) + 2$ and $f(u) + 3$ until $u$ is placed.
\end{itemize}
At every vertex of $S$, take all its non-leaf children not yet placed
in the prefix; if their count is odd, retain one leaf child of that
vertex (such a leaf exists at every non-hub because its total child
count is even, and at $A, B$ by the leaf supply). Partition each
retained child list into pairs. Process the pairs in parent-first
order, letting $p$ be the parent label. For each pair choose an even
$y \in [40I, 1000I]$ by the spacing rule, assigning $u$ label $y$ if
$u$ belongs to the pair (the parent of $u$ has label $1$ or at least
$40I$, since $B, v$ are children of $u$). Place the pair as follows:
\begin{itemize}
\item $p = 1$: labels $y, y + 5$, occupying $\{y, y + 1\}$ and
$\{y + 5, y + 6\}$ (plus $\{y + 2, y + 3\}$ if $u$ receives $y$);
\item $p = 2$: labels $y, y + 1$, occupying $[y, y + 3]$;
\item $p = 3$: labels $y, y + 1$, occupying $\{y, y + 1\}$ and
$\{y + 3, y + 4\}$;
\item $p \ge 40I$: labels $y, y + 1$, occupying $\{y, y + 1\}$ (or
$[y, y + 3]$ if $u$ receives $y$) and $\{y + p, y + p + 1\}$.
\end{itemize}
For every occupied pair $\{x, x + 1\}$ starting at an odd integer $x$
(namely $\{y + 5, y + 6\}$ for $p = 1$, $\{y + 3, y + 4\}$ for $p = 3$,
and $\{y + p, y + p + 1\}$ when $p \ge 40I$ is odd), add the pair
$\{x - 1, x + 2\}$ of difference $3$ using a leaf at $B$. These extra
positions lie at distance $1$ from $\{x, x + 1\}$ and never collide
within a batch or across batches by the spacing rule. Every maximal
occupied block beyond the initial odd-length prefix now starts at an
even integer and ends at an odd integer. Consequently all remaining
gaps inside $[1, H]$ have even length and are filled by leaves at $A$.

\paragraph{Subcase 2b: A common neighbour $D$ of degree $2$.}
Suppose $ADB$ is a path with $\deg_T(D) = 2$ and every vertex in
$S \setminus \{A, B, D\}$ has odd degree. Assign $f(A) = 1$, $f(D) = 3$,
and $f(B) = 5$ ($b = 5$), producing sums $4$ and $8$. Add the pairs
$\{2, 7\}$ and $\{6, 11\}$ at $B$ and $\{9, 10\}$ at $A$ to fill
$[1, 11]$.

Pair all remaining children of $S$ (excluding the edges of $ADB$) by
retaining one leaf child where needed, exactly as in Subcase~2a. Every
parent label satisfies $p \in \{1, 5\}$ or $p \ge 40I$. Processing pairs
in parent-first order with even $y \in [40I, 1000I]$ chosen by the
spacing rule, use labels $y, y + 7$ when $p = 1$ (occupying
$\{y, y + 1\}$ and $\{y + 7, y + 8\}$) and labels $y, y + 1$ otherwise
(occupying $\{y, y + 1\}$ and $\{y + p, y + p + 1\}$). Whenever a pair
$\{x, x + 1\}$ begins at an odd integer $x$ (necessarily the second
pair, with $x \ge y + 5$), add the pair $\{x - 1, x + 4\}$ at $B$ and
$\{x + 2, x + 3\}$ at $A$, expanding $\{x, x + 1\}$ to $[x - 1, x + 4]$
from an even start to an odd end without colliding with $\{y, y + 1\}$
or any other batch (as the spacing margin is $9 > 1 + 3$). Every
remaining gap in $[1, H]$ has even length and is filled by leaves at
$A$.

Since two vertices in a tree have at most one common neighbour, Cases~1
and~2 exhaust all trees.
\end{proof}

\section{Large leaf counts away from a single vertex}\label{sec:dense}

We first prove an exact interval tiling lemma for prescribed
differences of large multiplicity, and then apply it to handle all
trees with unbounded average leaf count away from the heaviest leaf
parent.

\subsection{Exact interval tiling by prescribed differences}

\begin{lemma}\label{lem:tail}
Let $h \ge 1$ and let $q_1, \dots, q_h \ge 20{,}000$ be integers with
$m = \sum_{d = 1}^{h} q_d$. An interval of $2m$ consecutive integers
can be partitioned into disjoint pairs using difference $d$ exactly
$q_d$ times ($1 \le d \le h$) if and only if
\begin{equation}\label{eq:tail-parity}
  \sum_{\substack{1 \le d \le h \\ d \text{ even}}} q_d \equiv 0 \pmod{2}.
\end{equation}
\end{lemma}

\begin{proof}
Since the sum of $2m$ consecutive integers has parity $m$ while a pair
$\{x, x + d\}$ has sum $2x + d \equiv d \pmod{2}$, any such partition
satisfies $\sum_{d \text{ odd}} q_d \equiv m \pmod{2}$, which is
equivalent to~\eqref{eq:tail-parity}.

For sufficiency we may translate freely. Suppose first that $h < 10$.
For each $2 \le d \le h$, tile successive intervals of length $2d$
using full groups of $d$ pairs of difference $d$ (pairing each
$j \in [1, d]$ with $j + d$). At most $1 + 2 + \dots + 8 = 36$ pairs
remain for $2 \le d \le 9$. Place each remaining odd difference $d$ as
$\{0, d\}$ inside a fresh translate of $[0, d]$ and fill the even
interior $[1, d - 1]$ with $(d - 1)/2$ pairs of difference $1$. The
remaining even differences are even in number by~\eqref{eq:tail-parity};
pair them arbitrarily as $d \le e$, place $\{0, d\}$ and $\{1, e + 1\}$
inside a fresh translate of $[0, e + 1]$, and fill the even gaps
$[2, d - 1]$ and $[d + 1, e]$ with pairs of difference $1$. Fewer than
$400$ pairs of difference $1$ are used; append all remaining copies of
difference $1$ as consecutive pairs.

Assume henceforth that $h \ge 10$.

\paragraph{Step 1: An auxiliary expander graph.}
We construct a simple graph $G$ on $[1, h]$ with at most $32h$ edges
and maximum degree at most $64$ such that every set $U \subset [1, h]$
of size $k \in [1, h/2]$ has at least $k/2$ edges leaving $U$. Let $G$
be the undirected union of $32$ independent uniform random permutations
of $[1, h]$, dropping loops and parallel edges. If a $k$-set $U$ has
fewer than $k/2$ edges to $[1, h] \setminus U$, then all $32$
permutations map $U$ into $U \cup W$ for some set $W$ of size
$\lfloor k/2 \rfloor$. Writing $x = k/h \le 1/2$, each permutation
satisfies this with probability at most $(1.5 x)^k$, and since
$r \mapsto (eh/r)^r$ increases on $(0, h]$ we have
$\binom{h}{\lfloor k/2 \rfloor} \le (2e/x)^{k/2}$. The union bound over
all $k \in [1, h/2]$ is at most
\begin{align*}
  \sum_{k = 1}^{\lfloor h/2 \rfloor}
    \binom{h}{k} \binom{h}{\lfloor k/2 \rfloor} (1.5 x)^{32k}
  &\le \sum_{k = 1}^{\lfloor h/2 \rfloor}
    \left[(e/x)(2e/x)^{1/2} (1.5 x)^{32}\right]^k \\
  &< \sum_{k \ge 1} (1/100)^k < 1,
\end{align*}
as the bracket increases on $(0, 1/2]$ and evaluates below $0.01$ at
$x = 1/2$. Fix a graph $G$ with this expansion property.

\paragraph{Step 2: A switchable terminal interval.}
Inside an interval $I_{\mathrm{res}}$ of $8000 h$ consecutive integers,
install translates of the following $4$-element configurations so that
any two elements from distinct copies lie at distance at least $2$:
\begin{itemize}
\item for each edge $de \in E(G)$, four copies of $\{0, d, e, d + e\}$,
each admitting either two pairs of difference $d$ or two of difference
$e$; initially pair two copies with difference $d$ and two with
difference $e$;
\item for each $1 \le d \le h - 2$, one copy of
$\{0, d, d + 1, 2d + 2\}$, initially paired as $\{(0, d), (d + 1, 2d + 2)\}$
(differences $d, d + 1$), while the alternative pairing
$\{(0, d + 1), (d, 2d + 2)\}$ changes the difference count vector by
$\mathbf{e}_{d + 2} - \mathbf{e}_d$.
\end{itemize}
There are fewer than $130 h$ copies, hence fewer than $520 h$ occupied
integers. Each previously occupied integer excludes at most $4 \cdot 3$
translates of a new $4$-element copy (of span at most $2h - 1$),
leaving at least $8000h - 2h - 6240h > 0$ valid translates at every
step.

Because distinct copies are separated by at least $2$, any maximal run
of occupied integers lies inside a single copy and has length at most
$4$, so consecutive free integers in $I_{\mathrm{res}}$ are at distance
at most $5$. Starting from the least free integer $z$, repeatedly
extract the largest even number of consecutive free integers lying in
$[z, z + h]$ and pair them by sorted extremes (smallest with largest,
second smallest with second largest, and so on). Each group uses
distinct differences at most $h$, and each non-final group advances the
least remaining free integer past $z + h - 5$ (since an omitted free
integer in $[z, z + h]$ is followed within distance $5$ by one beyond
$z + h$). As $h \ge 10$, each non-final step advances by at least
$h - 4 \ge h/2$, giving at most $16{,}001$ groups. Let $s_d$ be the
resulting initial count of difference $d$ in $I_{\mathrm{res}}$. The
first switches contribute at most $4 \cdot 64 = 256$ copies of $d$, the
second at most $2$, and the free groups at most $16{,}001$; hence
$s_d < 17{,}000$ for every $d$.

\paragraph{Step 3: Prescribed bounded adjustments.}
We claim that switching configurations inside $I_{\mathrm{res}}$ can
attain difference counts $s_d + t_d$ for any integer vector
$(t_1, \dots, t_h)$ satisfying
\begin{equation}\label{eq:tail-adjust}
  -2 \le t_d \le 1, \qquad
  \sum_{d = 1}^{h} t_d = 0, \qquad
  \sum_{\substack{1 \le d \le h \\ d \text{ even}}} t_d \equiv 0 \pmod{2}.
\end{equation}
Along each of the two parity chains (odd indices and even indices),
toggle the second-kind switch at $d \le h - 2$ precisely when the
partial sum $\sum_{j \le d,\, j \equiv d \pmod 2} t_j$ is odd. Both
parity chains have even total by~\eqref{eq:tail-adjust}, so no toggle
is needed past $h - 2$. The resulting shift $p_d \in \{-1, 0, 1\}$
satisfies $p_d \equiv t_d \pmod{2}$, whence $b_d = (t_d - p_d)/2 \in
\{-1, 0, 1\}$ is integral and $\sum_{d = 1}^{h} b_d = 0$.

Give every edge of $G$ capacity $2$ in each direction. For any subset
$U \subset [1, h]$, the net demand $|\sum_{d \in U} b_d|$ is at most
$\min(|U|, h - |U|)$, which is at most twice the number of edges of $G$
crossing between $U$ and $[1, h] \setminus U$ by Step~1. By the
integral max-flow min-cut theorem, there is an integral flow on $G$
with net inflow $b_d$ at every vertex $d$ and flow at most $2$ along
each edge. After cancelling opposing flows on each edge, each unit of
flow from $d$ to $e$ is realised by switching one copy of
$\{0, d, e, d + e\}$ from difference $d$ to difference $e$, altering
the count vector by $2b$. Combining both switch families yields shift
$p + 2b = t$.

\paragraph{Step 4: Tiling the main prefix.}
Reserve $I_{\mathrm{res}}$ at the upper end of the target interval of
length $2m$. In the remaining prefix of length $2k + 2h$, where
$k = \sum_{d = 1}^{h} (q_d - s_d - 1)$, we must realise $q_d - s_d$
copies of each difference $d$ up to an adjustment $t_d$ absorbed by
$I_{\mathrm{res}}$. Note that $q_d - s_d - 1 \ge 20{,}000 - 17{,}000
- 1 > 0$.

Place $q_d - s_d - 1$ copies of each $d$ in nondecreasing order of $d$,
each time pairing the least unused integer $z \ge 1$ with $z + d$. The
upper ends increase strictly, avoiding collisions. At the final pair
$z \le 2k - 1$ (since $2k - 2$ integers were used previously), so
$z + h < 2k + 2h$. Every integer up to $z$ is occupied, every integer
above $z + h$ is free (with suffix length $2k + h - z \ge h + 1$, so
$z + h + 1$ lies in the interval and is free), and $2h$ free integers
remain in $[z + 1, 2k + 2h]$. Pair the free integers in
$[z + 1, z + h]$ (adjoining $z + h + 1$ if their count is odd) by
sorted extremes; their diameter is at most $(z + h + 1) - (z + 1) = h$,
so each difference in $[1, h]$ occurs at most once. The remaining
suffix is an uninterrupted interval of even length $2r \le 2h$; split
it into at most two consecutive even-length intervals of lengths
$2\lfloor r / 2 \rfloor$ and $2\lceil r / 2 \rceil \le h + 1$, and pair
each by sorted extremes (each using every difference in $[1, h]$ at
most once). Letting $a_d$ be the count
of difference $d$ across these $2h$ free integers, we have
$0 \le a_d \le 3$ and $\sum_{d = 1}^{h} a_d = h$. Setting
$t_d = 1 - a_d$ gives $-2 \le t_d \le 1$ and $\sum_{d = 1}^{h} t_d = 0$.
Since the union of the prefix pairing and the initial pairing of
$I_{\mathrm{res}}$ partitions an interval of length $2m$, its even
differences are even in number, and comparing with~\eqref{eq:tail-parity}
yields $\sum_{d \text{ even}} t_d \equiv 0 \pmod{2}$. Step~3 completes
the partition.
\end{proof}

\subsection{Large leaf counts away from one vertex}

\begin{theorem}\label{thm:dense}
Let $(T_m)_{m \ge 1}$ be a sequence of trees with $I = I(T_m)$
non-leaves, leaf counts $q_v$ at non-leaves $v$, and a vertex $g$
maximising $q_v$. If $I \to \infty$, $\frac{1}{I}\sum_{v \neq g} q_v
\to \infty$, and $q_v \le 10^4 I$ for every $v \neq g$, then $T_m$
admits an SSA labelling for all sufficiently large $m$.
\end{theorem}

\begin{proof}
Fix the constants
\[
  R = 10^7, \qquad B = 10^6, \qquad \varepsilon = 10^{-4}.
\]
An absolute lower bound $Q$ on the leaf count of selected \emph{donor}
vertices will be chosen sufficiently large in Step~4; all space and
multiplicity bounds in Steps~1--3 are independent of $Q$. Throughout,
$o(\cdot)$, $O(\cdot)$, and $\omega(\cdot)$ refer to $I \to \infty$.

\paragraph{Step 1: Selecting donors and ordering the non-leaf core.}
Root the non-leaf subtree $S$ at $g$. Since $q_v \le 10^4 I$ for all
$v \neq g$, the vertices $v \neq g$ with $q_v \ge Q$ have total leaf
count $\omega(I)$. Partition these vertices into the children of $g$
and four classes according to depth modulo $4$ among non-children of
$g$, and pick a class $\mathcal{C}$ of maximum total leaf count. If any vertex $v \neq g$ of even full degree in $T$ has the same depth
residue modulo $4$ as $\mathcal{C}$ and is not already outside
$\mathcal{C}$, remove one such vertex $w^*$ from $\mathcal{C}$
(reserving it outside the donor set); this deletes at most
$10^4 I$ leaves, so the remaining class $\mathcal{C}'$ still has total
leaf count $\omega(I)$ and size $|\mathcal{C}'| \to \infty$.

Group $\mathcal{C}'$ by parent in $S$. Call the parent of a group a
\emph{donor parent}. If a single group contains more than three
quarters of $|\mathcal{C}'|$ and at least half of its total leaf count
(which holds automatically when $\mathcal{C}$ consists of children of
$g$), retain only that group (\emph{one-parent case}). Otherwise
partition whole groups into a \emph{primary family} carrying at least
half the total leaf count and an \emph{auxiliary family} containing at
least $|\mathcal{C}'|/4$ vertices (\emph{split case}): if some single
group exceeds $3|\mathcal{C}'|/4$, place it in the auxiliary family;
otherwise choose a single group of size between $|\mathcal{C}'|/4$
and $3|\mathcal{C}'|/4$ if one exists. If none exists, accumulate
groups of size below $|\mathcal{C}'|/4$ until reaching a quarter.
In either split with both sides of size at least a quarter, designate
the side carrying more leaves as primary, breaking ties arbitrarily.

Let $u_1 \ge u_2 \ge \dots \ge u_s$ be the leaf counts in the primary
family (or the single group in the one-parent case). Define geometric
scales $D_j = R^j$ for $1 \le j \le J$, where $J$ is maximal with
$D_J \le s/10$. Because the first $R$ vertices contribute at most
$10^4 R I = O(I)$ leaves and the block from rank $D_j$ to just before
$D_{j+1}$ (or through $s$ for $j = J$) contributes at most
$10 R D_j u_{D_j}$, we obtain
\[
  \sum_{j = 1}^{J} D_j u_{D_j} = \omega(I),
\]
and in particular $J \to \infty$. Set $h = D_J$. In the one-parent
case, choose the first $h$ vertices as donors so that the first $D_j$
donors will receive labels in $[1, D_j]$ for each $j$. In the split
case, select cumulatively $(1 - \varepsilon) D_j$ primary donors
through scale $j$ in nonincreasing order of leaf count, together with
$\varepsilon D_J$ auxiliary donors from the auxiliary family (which has
size at least $s/4 \ge 2.5 D_J > \varepsilon D_J$).

In both cases, the $h$ donors form an independent set in $S$. Call the
parents in $S$ of \emph{selected} primary donors \emph{primary donor
parents} (at most $h$ vertices), and call the parents of
\emph{selected} auxiliary donors \emph{auxiliary donor parents} (at
most $\varepsilon h$ vertices); any parent of only unselected vertices
of $\mathcal{C}'$ is classified as ordinary. Every donor parent other
than $g$ lies at the single depth residue preceding the donor class
modulo $4$; in particular, the reserved vertex $w^*$ (when present) is
never a donor parent. Assign non-donor vertices
\emph{types}: the root $g$ has a unique type; primary donor parents and
auxiliary donor parents have distinct types; and all other non-leaves
(\emph{ordinary} vertices) are typed by their depth modulo $4$ together
with whether their parent is a primary donor, an auxiliary donor, or
neither. Give donors auxiliary comparison types recording their scale
$j$ of first inclusion (with a separate type for auxiliary donors).
In the one-parent case, fix an arbitrary order of donors within each
scale and index those siblings in the same order.

Order all vertices of $S$ lexicographically by the sequence of vertex
types read upwards to the root, breaking ties by the sequence of
sibling indices read downwards from the root. Choose the total order on
types so that primary-donor scale types increase with $j$, and whenever
an ordinary type has parents of multiple non-donor types, the order of
those parent types agrees with the numerical band order fixed in
Step~2. This is consistent because children of primary donors,
auxiliary donors, and non-donors have separate types. Within every
type, the parent order is nondecreasing, and the number of non-donor
types is absolutely bounded.

\paragraph{Step 2: Labelling the core.}
Set $M = 10^4 B I$. Assign the non-root non-donor types disjoint bands
\[
  [4^i M,\ 4^i M + M/10], \qquad i = 1, 2, \dots,
\]
in type order, and let the root label $H = f(g)$ be the next power of
$4$ times $M$ (or that integer plus $1$ to adjust parity). Thus
$H = O(I)$ exceeds twice every other non-leaf label. All non-donor
labels within each type will increase with gaps of at least $100$, and
every non-donor parity may be prescribed with at most one odd non-root
label.

We enforce the parity condition
\begin{equation}\label{eq:dense-parity}
  \sum_{v \in S} (1 + \deg_T(v)) f(v) \equiv n \pmod{2}.
\end{equation}
If every vertex of $T$ has odd degree, then $n$ is even
and~\eqref{eq:dense-parity} is automatic. Otherwise some vertex of even
degree exists outside the donor set: pick an even-degree ordinary
vertex if one exists (including $w^*$ if any donor had even degree),
else $g$ if $\deg_T(g)$ is even, else an even-degree donor parent. In
the last case every donor has odd degree, so donor labels do not
affect~\eqref{eq:dense-parity} and the required parity of that donor
parent is known before labelling the donors. In the first two cases
the chosen vertex is labelled after all donors, so its parity can be
adjusted last to satisfy~\eqref{eq:dense-parity}.

Label primary donor parents (other than $g$) in type order at
consecutive multiples of $B$ from the start of their band, adding $1$
if an odd label was prescribed. In the one-parent case, give the donors
labels $1, \dots, h$ in scale order; their sums with their single
parent form a consecutive run immediately above its label.

In the split case, assign each scale-$j$ batch of primary donors in
type order using strictly increasing unused labels in
$(D_{j - 1}, D_j]$ ($D_0 = 0$), excluding residues
$0, \pm 1, \pm 2 \pmod{B}$ and skipping any trial label whose sum with
the donor's parent equals a sum from an earlier scale. Within scale $j$,
parent labels are nondecreasing, so successive trial sums strictly
increase; earlier scales forbid at most $D_{j - 1}$ trials, and the
residue exclusions forbid at most $5 D_j / B + 5$ trials (and prevent
any sum from colliding with a primary parent label). Total exclusions
are below $\varepsilon (D_j - D_{j - 1})$, so all required primary
donors are placed with distinct sums. Assign the remaining unused
integers in $[1, h]$ in increasing order to the auxiliary donors in type order, and
label auxiliary donor parents in type order inside their band with
spacing at least $100$ (step $2$ at the prescribed parity), skipping at
most $h$ previously created sums with auxiliary donors; since auxiliary
donor labels increase along each parent's children, new sums strictly
exceed earlier ones.

For auxiliary parents and ordinary types always take the least
eligible label starting at the band minimum, respecting the chosen
parity and spacing. Label each ordinary type in type order with spacing
at least $100$ inside its band. If the parent is a donor, avoid every earlier
label and donor-edge sum in the band at both the trial label and its
new sum, costing at most $4I$ skips of step $2$ per band because both
trial labels and trial sums strictly increase.

Since adjacent non-donor vertices lie at different depths modulo $4$,
they have distinct types $i \neq j$, and their edge sum falls in
$[(4^i + 4^j)M, (4^i + 4^j)M + M/5]$. By base-$4$ uniqueness, all
single-type bands (together with their $+h$ donor-sum extensions) and
all two-type sum bands are pairwise disjoint. The depth residues
modulo $4$ determine which type is the child in each pair. Thus there
is one ordered list of children with nondecreasing parent labels, so
the sums increase with spacing at least $100$. Edges at $g$ have
distinct sums $H + f(v) > H$ above all smaller positions. Hence the
core labelling is injective, and for every $1 \le j \le J$, all but at
most $\varepsilon D_j$ differences in $[1, D_j]$ belong to donors with
at least $u_{D_j}$ leaves.

\paragraph{Step 3: Placing non-donor leaves and making vacancies dense.}
We place all leaves of non-donor vertices, except for whole groups of
$H$ leaves at $g$ (each tiling an interval of length $2H$ by pairing
its two halves) which will be appended at the very end.

First work inside $[1, 2H - 1]$. In the one-parent case with parent
distinct from $g$, split $[1, H - 1]$ at the contiguous occupied block
formed by that parent and its $h$ donor sums; otherwise treat
$[1, H - 1]$ as one interval. In each resulting interval having an odd
number of vacancies, choose a vacant integer $x < H$ inside a gap
between bands at distance exceeding $2h$ from all donor-parent regions
(and their margins below), and spend one root leaf on $\{x, x + H\}$;
the upper site $x + H$ is vacant because only sums with $g$ exceed $H$
and $x$ is not a vertex label. The number of vacancies above $H$ is now
even as well. Set aside all complete groups of $H$ among the remaining
root leaves. Beyond $2H - 1$, place the fewer than $H$ leftover root
leaves together with all leaves of the at most one odd-labelled
non-donor other than $g$. These $O(I)$ pairs of differences at most $H$
fit into an even-length region of $O(I)$ integers with no run of more
than two consecutive occupied integers, by keeping each new pair at
distance at least $2$ from all previously placed pairs in the region
(at most $12$ starts excluded per earlier pair).

Every remaining non-donor leaf now has an even parent label
$d \in [2, H]$. Split these pairs as evenly as possible into two lists
(sizes $k_0, k_1$ differing by at most $1$), with $k = \min(k_0, k_1)$.
Allocate a fresh interval of $2P$ integers, where $P = 2k + 10 H$,
splitting it into the odd-parity lane and the even-parity lane, each
indexed $1, \dots, P$ so that a physical difference $d$ becomes lane
step $d/2 \le H/2$. Process the first list in nondecreasing order on
the odd lane starting at index $6H + 1$ and moving right (each time
pairing the least free lane index $z$ with $z + d/2$); process the
second list in nondecreasing order on the even lane starting at index
$P - 6H = 2k + 4H$ and moving left. In each lane, the second ends move
monotonically, preventing collisions; placing $l$ pairs occupies every
index in the first $2l - H$ positions of its ray (when positive) and
stays within the first $2l + H$ positions (since pending upper ends lie
within $H/2$ of the last start). Since $l \in \{k, k + 1\}$, both lists
fit inside $[1, P]$.
\begin{itemize}
\item If $2k > 2H$, then both lanes are completely occupied throughout
lane indices $[6H + 1, 2k + 4H]$. Remove this completely filled middle
physical interval. On the left piece (indices $[1, 6H]$), every odd
site is vacant, and the number of occupied sites is
$2k_1 - (2k - 2H) \equiv 0 \pmod{2}$, leaving an even number of
vacancies. Symmetrically, on the right piece (indices
$[2k + 4H + 1, P]$), every even site is vacant and the vacancy count is
even.
\item If $2k \le 2H$, then $2P \le 24H = O(I)$ and every lane index
either has its odd site vacant (indices $\le 6H$) or its even site
vacant (indices $> 2k + 4H$).
\end{itemize}
In either case, only $O(H)$ sites remain outside the deleted middle
interval, with consecutive vacancies at distance at most $3$.

Returning to $[1, 2H - 1]$, ignore the occupied prefix $[1, h]$ of
donor labels (and $[H + 1, H + h]$ if $g$ is the donor parent). In the
split case, the primary and auxiliary donor-parent bands (including
their donor sums) each occupy a region of length $O(Bh)$: in the
primary band, every integer immediately preceding a multiple of $B$ is
vacant (so consecutive vacancies lie within distance $2B$); in the
auxiliary band, only $\varepsilon h$ sums occur alongside parents
spaced by at least $100$ (so consecutive vacancies lie within distance
$h/4$ for large $h$). Surround each of these two regions by margins of
$h$ vacant integers on either side (adjusting boundaries by at most $1$
from left to right so every piece has an even number of vacancies).
Within each exceptional region, repeatedly take the largest even number
of consecutive vacancies in $[z, z + h]$ starting from the least
remaining vacancy $z$, and pair them by sorted extremes; each non-final
step advances by at least $h/2$, using $O(B)$ copies of each difference
in $[1, h]$.

After removing these filled prefixes and regions, all remaining
vacancies form a bounded number of even-length lists of total size
$O(I)$ in which consecutive vacancies within each list are at distance
at most $10$. Within each ordinary band the labels and the donor-edge
sums each separately have spacing at least $100$, so a run of occupied
sites has length at most two. In each two-type sum band the sums
themselves have spacing at least $100$.

\paragraph{Step 4: Matching vacancies and completing donor leaves.}
We use the following elementary matching fact: if $D \ge R$ and at most
$\varepsilon D$ differences in $[1, D]$ are unavailable, then any
even-sized set $X$ of $m' \ge D/25$ integers of diameter at most $D$
can be partitioned into pairs using each available difference at most
$2000$ times. Indeed, consider a maximum such matching. If two sites
$x, y \in X$ remain uncovered, call a difference \emph{forbidden} if it
is unavailable or already used at least $1999$ times. At most
$\varepsilon D + (D + 1)/3998 < 0.0004 D$ differences are forbidden, so
each of $x, y$ has fewer than $0.0008 D < D/1000$ sites of $X$ at
forbidden distance. No two uncovered sites can be at an allowed
distance, so at most $D/1000 + 1$ sites are uncovered. Hence at least
$m' - D/1000 - 1 \ge 0.039 D - 1$ sites are matched, giving at least
$0.039 D - 2$ oriented matched pairs $(p, r)$. Fewer than $2 D/1000$
oriented pairs fail $|x - p|$ or $|y - r|$ being allowed, so some
oriented matched pair $(p, r)$ allows replacing $\{p, r\}$ by
$\{x, p\}$ and $\{y, r\}$ (even if $|x - p| = |y - r|$, that difference
was used at most $1998$ times previously), contradicting maximality.

Let $C$ be a fixed integer upper bound for the sum of $20{,}000$ (reserved for \cref{lem:tail}),
the $O(B)$ copies spent in the exceptional regions of Step~3, and one
copy per remaining vacancy list. Choose $Q > 2C$. Set
$w_j = u_{D_j} - C$ for $1 \le j \le J$ and $w_{J + 1} = 0$. At each
scale $j$, form $\lfloor (w_j - w_{j + 1})/2000 \rfloor$ disjoint
supply groups, each assigned capacity $2\lfloor D_j/24 \rfloor$ sites
and drawing from its own $2000$ layers of leaf quota among the donors
in $[1, D_j]$ with at least $u_{D_j}$ leaves. Use disjoint blocks of
$2000$ leaf indices in $(C+w_{j+1},C+w_j]$ at each eligible donor.
Each group's capacity is at least $D_j/13$. Since $D_0=0$ and
$D_{j-1}\le D_j/R$, telescoping gives total capacity at least
\[
  \frac{1-1/R}{26000}\sum_{j=1}^J D_j w_j
  -\frac1{13}\sum_{j=1}^J D_j = \omega(I),
\]
as $\sum_j D_j=O(h)$. This exceeds the $O(I)$ remaining vacancies.

Sweep through the remaining vacancy lists using the supply groups:
while a list has at least the current group's capacity
$m' = 2\lfloor D_j/24 \rfloor \ge D_j/25$ vacancies left, extract $m'$
consecutive vacancies (diameter at most $10 m' < D_j$) and pair them
using the matching fact above; once fewer than $m'$ vacancies remain in
a list, finish the whole list by pairing its sorted extremes (diameter
at most $10 m' < D_j \le h$), using the extra allowance of one copy per
difference. Advance to a new supply group only after a full batch.

We have now filled a consecutive interval $[1, 2t - 1]$ for some $t$,
and every remaining unplaced leaf (other than the complete root groups
of size $H$) belongs to a donor, with at least $20{,}000$ copies left
for every difference $d \in [1, h]$. Subtracting the sum of
$[1, 2t - 1]$ (which has parity $t$) from~\eqref{eq:dense-parity} shows
that the remaining leaves have an even number of even parent labels
(removing complete groups of $H$ root leaves preserves this parity, as
either $H$ is odd or a group of $H$ leaves removes an even number of
copies of $H$). Applying \cref{lem:tail} to all
remaining donor leaves and appending the complete groups of $H$ root
leaves partitions $[1, 2n - 1]$.
\end{proof}

\section{Hypergraph matching and the additive reserve lemma}\label{sec:prelim}

In this section we establish three probabilistic tools used in
\cref{sec:paths,sec:sparse-parents,sec:three-part,sec:many-parents}:
a symmetric hexagon transition law, an elementary weighted hypergraph
matching bound, and an additive reserve lemma for tiling balanced
inventories with a single exact integer invariant.

\subsection{A symmetric hexagon distribution}

\begin{lemma}\label{lem:hexagon}
\begin{enumerate}
\item On the real square $[-\tfrac{1}{2}, \tfrac{1}{2}]^2$, the
density
\[
  K(x, y) = 4 \max(|x|, |y|, |x + y|)\, \ind_{\{|x + y| \le 1/2\}}
\]
is invariant under permutations of $(x, y, -x - y)$ and has uniform
marginals on $[-\tfrac{1}{2}, \tfrac{1}{2}]$ for $x$, $y$, and $x + y$.
Equivalently, setting $u = x + \tfrac{1}{2}$ and
$v = \tfrac{1}{2} - y$, the density
\[
  P_{\mathrm{hex}}(u, v)
  = 4 \max\bigl(|u - \tfrac{1}{2}|,\, |v - \tfrac{1}{2}|,\, |u - v|\bigr)\,
    \ind_{\{|u - v| \le 1/2\}}
\]
on $(0, 1)^2$ has uniform projections onto $u \in (0, 1)$,
$v \in (0, 1)$, and $u - v \in (-\tfrac{1}{2}, \tfrac{1}{2})$.
\item For any integer $a \ge 1$, let $Q = 2a + 1$. The symmetric
matrix on $\{-a, \dots, a\}^2$ defined by
\[
  P(i, j)
  = \frac{\max(|i|, |j|, |i + j|)}{a(a + 1)}\, \ind_{\{|i + j| \le a\}}
\]
is stochastic and invariant under permutations of $(i, j, -i - j)$. If
$i$ is uniform on $\{-a, \dots, a\}$ and $j$ is sampled from $P(i, \cdot)$,
then $i$, $j$, and $i + j$ are each uniform on $\{-a, \dots, a\}$, and
every atom has probability at most $1 / (Q(a + 1)) \le 2 / Q^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i) and $x \in [0, \tfrac{1}{2}]$, splitting the integral over
$y \in [-\tfrac{1}{2}, \tfrac{1}{2} - x]$ at $-x$ and $0$ gives
\[
  \int_{-1/2}^{1/2 - x} K(x, y)\, dy
  = 4\left(2 \int_x^{1/2} z\, dz + x^2\right) = 1.
\]
Simultaneous negation $(x, y) \mapsto (-x, -y)$ handles
$x \in [-\tfrac{1}{2}, 0)$, and symmetry under permutations of
$(x, y, -x - y)$ yields the uniform marginals. Substituting
$x = u - \tfrac{1}{2}$ and $y = \tfrac{1}{2} - v$ gives
$x + y = u - v$ and the second formulation.

For~(ii) and $0 \le i \le a$, the row numerator sums to
\[
  \sum_{j = -a}^{a - i} \max(|i|, |j|, |i + j|)
  = 2 \sum_{z = i + 1}^{a} z + (i + 1) i = a(a + 1).
\]
Negation handles $i < 0$, and symmetry in $(i, j, -i - j)$ gives the
uniform marginals and the bound $P(i, j) \le a / (a(a + 1)) = 1 / (a + 1)$.
\end{proof}

\subsection{An elementary weighted matching bound}

\begin{lemma}\label{lem:matching}
Let $R \ge 100$ be an integer, and let $\mathcal{H}$ be a finite
weighted multihypergraph with at most $4n$ vertices (tokens) and
nonempty hyperedges of size at most $r = 2R$. Suppose each hyperedge
$e$ has weight $w_e \ge 0$ and score $c_e \in [0, R]$ such that
\begin{itemize}
\item every token $x$ has load $\sum_{e \ni x} w_e \le 1$;
\item every pair of distinct tokens $\{x, y\}$ has pair load
$\sum_{e \supseteq \{x, y\}} w_e \le R^{-6R}$;
\item the total weighted score satisfies $V = \sum_e w_e c_e \le n$.
\end{itemize}
Then $\mathcal{H}$ contains a matching of total score at least
$V - n / R$.
\end{lemma}

\begin{proof}
Set $t = 1 / (10 R^2)$ and $J = \lceil (2 \ln R) / t \rceil \le 30 R^3$.
We run $J$ rounds of Poisson thinning. At the start of each round, pad
the load of every surviving token up to $1$ by attaching a dummy
singleton hyperedge of score $0$. Sample independent Poisson random
variables of mean $t w_e$ on all hyperedges (including dummies). Add to
the matching every real hyperedge whose count is $1$ and which meets no
other hyperedge (real or dummy) of positive count. Delete all tokens
touched by any positive count, discard all dummies and all real
hyperedges meeting a deleted token, and multiply each surviving real
hyperedge's weight by $\exp(t(|e| - 1))$. Letting $L_x$ denote the
resulting pre-trimming load of each surviving token $x$ (and setting
$L_x = 0$ if $x$ was deleted), divide each surviving real hyperedge's
weight by $\prod_{x \in e} \max(1, L_x)$ so that all token loads return
to at most $1$.

Since $J t r \le 4 R \ln R + 2 t R$, throughout all $J$ rounds the
pair load of any two distinct tokens before trimming stays at most
\[
  \lambda = R^{-6R} e^{J t r} \le 2 R^{-2R} \le R^{-100}.
\]
Condition on the state at the start of a round. For a surviving real
hyperedge $e$, the total weight of all hyperedges (including dummies)
meeting $e$ is at most $|e|$ (by unit token loads), so $e$ is selected
with probability at least $t w_e e^{-t |e|} \ge t w_e e^{-t r}$, and
$e$ survives untouched with probability at least $e^{-t |e|}$. After
multiplying by $e^{t(|e| - 1)}$, the expected score mass before
trimming is at least $e^{-t}$ times the round's starting score mass.

To bound the trimming loss, fix a token $x$ and condition on its
survival; the Poisson counts on hyperedges not containing $x$ retain
their independent product law. For each real hyperedge $e \ni x$, the
total weight (including dummies) of hyperedges meeting
$e \setminus \{x\}$ and avoiding $x$ is at least
$(|e| - 1) - \binom{|e|}{2}\lambda$ by inclusion--exclusion over pairs.
Therefore $e$ survives with conditional probability at most
$\exp\bigl(-t(|e| - 1) + t\binom{|e|}{2}\lambda\bigr)$, giving
\[
  \E[L_x \mid x \text{ survives}] \le e^{t r^2 \lambda}.
\]
Write $\ell_{xy} = \sum_{e \supseteq \{x, y\}} w_e$ for real pair
loads at the start of the round. Toggling the zero/nonzero indicator of
any hyperedge $f \not\ni x$ changes the grown load $L_x$ by at most
$e^{tr} \sum_{y \in f} \ell_{xy}$, and that indicator is $1$ with
probability at most $t w_f$. By the martingale variance bound for
independent indicators,
\[
  \Var(L_x \mid x \text{ survives})
  \le t e^{2tr} \sum_{f \not\ni x} w_f
      \left(\sum_{y \in f} \ell_{xy}\right)^2
  \le t e^{2tr} r^2 \lambda,
\]
using $\ell_{xy} \le \lambda$, $\sum_{y \neq x} \ell_{xy} \le r$, and
unit padded loads on every $y$. Hence
\[
  \E\bigl[(L_x - 1)_+\bigr]
  \le \bigl(e^{t r^2 \lambda} - 1\bigr) + \sqrt{t e^{2tr} r^2 \lambda}
  \le R^{-48}.
\]
Because $1 - \prod_i b_i \le \sum_i (1 - b_i)$ for $b_i \in [0, 1]$ and
$c_e \le R$, the expected score lost to trimming in one round is at
most $R \sum_x \E[(L_x - 1)_+] \le 4 n R^{-47}$.

Writing $V_i$ for the remaining score mass before round $i$ ($V_0 = V$),
we obtain $\E[V_i] \ge e^{-it} V - 4 i n R^{-47}$, so the expected
score of the constructed matching is at least
\begin{align*}
  t e^{-tr} \sum_{i = 0}^{J - 1} \E[V_i]
  &\ge e^{-tr}(1 - e^{-Jt}) V - 4 t J^2 n R^{-47} \\
  &\ge e^{-tr}(1 - R^{-2}) V - 4 t J^2 n R^{-47}
  \ge V - n / R,
\end{align*}
since $t r = 1 / (5R)$ and $R \ge 100$. Thus a matching of score at
least $V - n / R$ exists.
\end{proof}

\subsection{An additive reserve lemma}

Let $F \ge 10^{1000}$ and $n \ge F^{10^9}$ be integers. Consider a
collection of at most $10n$ tokens partitioned into a fixed number of
parts, each token $v$ carrying an integer value $\operatorname{val}(v)
\in [-4n, 4n]$. Fix a hypergraph $\mathcal{H}$ of \emph{legal
hyperedges}, each consisting of $k \le 14$ distinct tokens with
prescribed positive multiplicities in every part and total value
$\sum_{v \in e} \operatorname{val}(v) = 0$. Call a token subset
\emph{balanced} if its part counts are a nonnegative integer multiple
of the hyperedge part counts and the sum of its token values is zero.

\begin{lemma}[Additive reserve lemma]\label{lem:reserve}
Under the hypotheses above, a balanced token set $V$ can be partitioned
into disjoint legal hyperedges provided the following four conditions
hold in the hypergraph induced on $V$. In particular, all companion
sets, pairs, forbidden sets and internal switch tokens below lie in $V$.
\begin{enumerate}
\item Every token $v \in V$ has at least $n / F$ pairwise disjoint
companion sets $C\subseteq V\setminus\{v\}$ such that $\{v\} \cup C$ is a legal hyperedge, and
$V$ contains at least $n / F$ pairwise disjoint legal hyperedges.
\item In one designated part, for every integer $1 \le h \le n / 100$
there are at least $n / F$ pairwise disjoint pairs of tokens of value
difference $h$ (lists for different $h$ need not be disjoint).
\item For any two disjoint subsets $X, Y \subset V$ of size at most
$10^8$ with identical part counts and equal total value, and any
forbidden set of at most $n / F$ tokens disjoint from $X \cup Y$, there
is a \emph{switch}: a set of at most $10^{15}$ fresh internal tokens
(disjoint from $X \cup Y$ and the forbidden set) that can be
partitioned into legal hyperedges together with $X$, and also together
with $Y$.
\item After deleting any balanced subset of at most $n / F$ tokens from
$V$, the remaining hypergraph admits a perfect fractional matching
whose pair loads are at most $F / n$.
\end{enumerate}
\end{lemma}

\begin{proof}
We construct an absorbing reserve $W \subset V$ in four steps and then
round the perfect fractional matching on $V \setminus W$. Throughout
Steps~1--4, whenever we allocate fresh tokens, companions, or switches,
we forbid all previously allocated tokens except the prescribed
terminals of the current operation (the total allocation remains
below $n / (10 F)$, well inside the allowance $n / F$).

\paragraph{Step 1: Multi-alternative selection gadgets.}
Suppose fewer than $n / (10 F)$ tokens have been allocated so far, and
let $Y_1, \dots, Y_p$ ($1 \le p \le 2^{161}$) be nonempty alternatives
of identical size $s \le 10^6$, identical part counts, and equal total
value (possibly intersecting). We build a fresh internal set that
partitions into legal hyperedges together with any single $Y_i$. Using
condition~(i), choose fresh pairwise disjoint companion sets (avoiding
all prior allocations and $\bigcup_{j = 1}^{p} Y_j$) for every
token in $Y_1$, and let $Z$ be their union; then $|Z| = (k - 1) s$, and
each $Y_i$ is disjoint from $Z$, and $Y_i\cup Z$ has the part counts and value
sum of $s$ legal hyperedges. For each $1 \le i \le p$, select a fresh set $W_i$ of $s$
disjoint legal hyperedges (of size $ks \le 1.4 \cdot 10^7$), and by
condition~(iii) install a switch $S_i$ between the disjoint sets
$Y_i \cup Z$ and $W_i$. To select alternative $i$, tile $Y_i \cup Z$
with $S_i$, tile $W_i$ by its own $s$ legal hyperedges, and for every
$j \neq i$ tile $W_j$ with $S_j$. The internal set
$Z \cup \bigcup_{i = 1}^{p} (W_i \cup S_i)$ has size at most
$10^{16}(p + 1)$.

\paragraph{Step 2: Oriented wires and balancing junctions.}
An \emph{oriented wire} of weight $h \in [1, n / 100]$ is a fresh pair
of tokens $\{u, u + h\}$ in the designated part (supplied by
condition~(ii)), together with a binary variable $b \in \{0, 1\}$
specifying that the head consumes the token of value $u + b h$ and the
tail consumes $u + (1 - b) h$. Relative to the $b = 0$ assignment,
setting $b = 1$ shifts the value consumed at the head by $+h$ and at
the tail by $-h$. At any node incident with wires, any finite list of
at most $2^{161}$ bit patterns having identical signed net weight
(plus optionally consuming one candidate external token whose value is
included in the balance) is enforced by a Step~1 gadget, provided that each pattern consumes
between $1$ and $10^6$ tokens and all patterns use the same number
of external tokens from the same part. Every global
assignment satisfying all node constraints consumes each wire token
exactly once. A \emph{signed wire} taking values in $\{-1, 0, 1\}$ is
realised as two oppositely oriented binary wires carrying the
difference of their bits.

For any $m \ge 1$ binary terminals of equal weight $h$ with fixed
signs, we build a \emph{balancing junction} allowing any bit assignment
of zero signed sum. Place one terminal at each of $m$ vertices and
form the multigraph $G_{\mathrm{junc}}$ obtained as the undirected
union of $40$ independent uniform random permutations on the $m$
vertices, dropping loops. If a set $U$ of size $i \in [1, m / 2]$ has
fewer than $i$ edges crossing to its complement, at least $39 i$ of its
$40 i$ permutation images remain inside $U$; since $j$ specified images
in a single permutation land in $U$ with probability at most
$(i / m)^j$, the failure probability is at most
\[
  \sum_{i = 1}^{\lfloor m / 2 \rfloor}
    \binom{m}{i} \binom{40 i}{i} (i / m)^{39 i}
  \le \sum_{i \ge 1} \bigl(40 e^2 2^{-38}\bigr)^i < 1.
\]
Fix such a multigraph and replace each undirected edge by one wire of
weight $h$ in each direction. By the integral max-flow min-cut theorem,
any integral vertex imbalance in $\{-1, 0, 1\}$ with total zero is
routed along the directed wires (since across every cut the net demand
is bounded by the smaller side). Enforce flow conservation at each
vertex by a Step~1 gadget: each vertex has at most $80 \cdot 2 + 1 = 161$
incident wires and at most $2^{161}$ allowed bit patterns. (At $m = 1$,
only bit $0$ is permitted.)

\paragraph{Step 3: Linear-cost displacement summation network.}
Suppose we are given $M \le 10n$ prescribed potential displacements
$c_1, \dots, c_M \in [-8n, 8n]$ with input bits $b_1, \dots, b_M \in
\{0, 1\}$; we construct a fixed network extending every binary
assignment with $\sum_{i = 1}^{M} c_i b_i = 0$. Let $d$ be the largest
odd integer with $d \le (n / 100)^{1/3}$, so $n / 110 < d^3 \le n / 100$.
Expand each $|c_i|$ in base $d$ as three digits $j_0, j_1, j_2 \in
[0, d - 1]$ plus a top quotient $q_i = \lfloor |c_i| / d^3 \rfloor < 880$.
At source $i$, attach one wire of weight $j_r d^r$ for each nonzero
digit $j_r$ ($r \in \{0, 1, 2\}$) and $q_i$ wires of weight $d^3$, all
active simultaneously when $b_i = 1$ and oriented away from source $i$
if $c_i > 0$ and towards it if $c_i < 0$. Each source uses at most
$1000$ wires of legal weights and contributes signed weight
$-c_i b_i$.

Process the three digit places $u = 1, d, d^2$ in order. At place $u$,
group incoming terminals by nonzero digit $1 \le j < d$ (including
carries from the previous place as digit $1$), letting $C_j$ bound the
absolute signed multiplicity at digit $j$. Initially count incoming
binary terminals, counting a signed wire twice. At later levels count
incoming signed wires. Process only groups with $C_j>0$ and omit empty junctions throughout. While any $C_j > 0$, pass
each digit-$j$ group through a balancing junction with one outgoing
signed remainder wire of weight $j u$ and $\lfloor C_j / 2 \rfloor$
pairs of equal-sign signed wires of weight $j u$ feeding auxiliary
split vertices; each split vertex converts a doubled signal of weight
$j u$ into one signed wire of weight $(2j \bmod d) u$ and (if $2j \ge d$)
one signed carry wire of weight $d u$, using the identity
$2j = (2j \bmod d) + d \lfloor 2j / d \rfloor$. Since $d$ is odd,
doubling permutes the nonzero digits modulo $d$, and capacities at the
next level are $\lfloor C_j / 2 \rfloor$. Summing across all levels at
place $u$, the total capacity is at most $2 C$ (where $C$ is the
initial capacity at place $u$), at most $C$ signed ordinary carries are
produced, and at most $d(1 + \log_2(2 + C))$ signed remainder wires
exit.

Split each signed remainder of digit $j$ into $j$ equal-sign unit
wires of weight $u$ via a chain using $j = (j - 1) + 1$, and feed all
$D \le d^2 (1 + \log_2(2 + C))$ resulting unit wires into one common
weight-$u$ junction. Since the global input sum is zero and all
unprocessed terms and carries are multiples of $d u$, the net imbalance
at this junction is divisible by $d$; provide $\lfloor D / d \rfloor$
outgoing signed carry wires of weight $d u$, each split back into $d$
equal-sign unit wires via the reverse chain. Finally, feed all top
weight-$d^3$ wires (which have net signed sum zero) into a single
balancing junction.

From place to place, initial raw capacities satisfy
$C_{\mathrm{next}} \le 1000 M + 2 C + 2 D / d$. Since
$1 + \log_2(2 + 10^6 n) < n^{0.05}$, iterating three times yields
$C\le 15000M+14n^{0.75}/d < 10^6n$ and $D\le n^{0.75}$ at
every place. At each digit junction the number of binary terminals is
at most $2C_j+2+4\lfloor C_j/2\rfloor\le6C_j$ for $C_j>0$, hence
at most $12C$ in total over all levels of that place. There are at
most $C$ doubling vertices. The common junction has at most $4D$
terminals, and the two sets of chains need at most $2D$ vertices.
A junction with $m$ terminals uses $m$ vertices and at most $80m$
internal wires. Including the top junction, the network thus uses
fewer than $10^{15}(M+n^{0.8})$ wires and auxiliary vertices.

\paragraph{Step 4: Building the reserve $W$.}
Set $U = F^{1000}$, $\varepsilon = U^{-4}$, and
$\ell = \lfloor U^{-64} n \rfloor$. Independently mark each token of
$V$ into $Q$ with probability $\varepsilon$, into $R$ with probability
$3\varepsilon$, or into neither. Every part has size at least $n / F$
by condition~(i), and each disjoint companion list or whole-hyperedge
list has mean count in $Q$ at least $(n / F)\varepsilon^{14} \ge
U^{-57} n$. By Chernoff bounds and a union bound over the at most
$10n + 30$ tests, we fix an outcome such that:
\begin{itemize}
\item in every part, $|R| \ge 2|Q|$ and $|Q| \ge U^{-6} n$, and the
total number of marked tokens across all parts is at most
$60 \varepsilon n$;
\item every token has at least $U^{-60} n$ pairwise disjoint companion sets lying
entirely in $Q$ (excluding the token itself), and at least $U^{-60} n$
disjoint legal hyperedges lie entirely in $Q$.
\end{itemize}

For each part of hyperedge multiplicity $r$, create
$s = |Q| + |R| - r\ell$ left slots (using the part's subsets $Q, R$)
and construct a bipartite graph of maximum degree at most $120$ between
these $s$ slots and the $|Q| + |R|$ marked tokens of that part that
retains a perfect matching after deleting any $r\ell$ tokens from $Q$.
To prove existence, form the union of $40$ independent uniform
injections from the $s$ left slots into a doubled copy of $R$ and $40$
from the $|Q| + |R|$ right tokens into a doubled copy of the left
slots, then project the doubled copies back. Since $r\ell < |Q|/2$,
both target sizes before doubling are at least $2s/3$ (and $|Q| + |R|
< 2s$). Singletons expand automatically, and the probability that some
subset of size $i \in [2, \lceil s/2 \rceil]$ on either side fails to
have at least $i$ neighbours (counted in $R$ for a set of slots,
and among the slots for a set of tokens) is at most
\[
  2 \sum_{i = 2}^{\lceil s / 2 \rceil}
    \left[(2 e s / i)^2 \bigl(3 i / (2s)\bigr)^{40}\right]^i < 1,
\]
as the bracket increases with $i / s$ and is below $0.002$ at $0.501$.
In any such graph, every left set of size at most $\lceil s / 2 \rceil$
expands into $R$ (which is untouched by deletions from $Q$), and
complementation via right expansion rules out any larger deficient left
set, establishing the robust perfect matching property by Hall's
theorem.

Choose $\ell$ disjoint legal hyperedges inside $Q$ as a reference
deletion, and fix a perfect matching in each part after deleting their
tokens. For each left slot, let $v_0$ be the value of its matched
reference token; its at most $120$ candidate neighbours of values $v$
define displacements $c_i = v - v_0 \in [-8n, 8n]$ (with $c_i = 0$
using an empty wire bundle). Connect all
$M \le 120 \cdot 60 \varepsilon n = 7200 \varepsilon n$ potential
displacements across all parts to a single Step~3 summation network,
and at each slot install a Step~1 gadget offering all candidate tokens
(consuming the chosen token together with its incident wire tokens,
setting the chosen candidate's bundle to $1$ and the others to $0$).
Each slot consumes at most $120\cdot1000+1$ tokens per option.
All candidate options at a slot have identical part counts and equal
total value. Including all marked tokens, wires, keys, private
hyperedges, and switches, the total size of the resulting reserve
inventory $W$ (which contains all of $Q \cup R$) is at most
\[
  10^{100}\bigl(7200 \varepsilon n + n^{0.8}\bigr) < n / (10 F),
\]
so every allocation fits inside the forbidden-set allowance. For any
balanced deletion $D \subset Q$ of the same part counts as the
reference deletion (i.e., $r\ell$ tokens in each part of multiplicity
$r$), the bipartite graphs provide perfect matchings on
$(Q \cup R) \setminus D$ whose displacement sum is zero; the Step~3
network therefore extends to a tiling of $W \setminus D$. Taking $D$ to
be the reference deletion and adjoining its $\ell$ legal hyperedges
also shows that $W$ itself is balanced.

\paragraph{Step 5: Rounding on $V \setminus W$ and absorption.}
By condition~(iv), $V \setminus W$ admits a perfect fractional matching
with pair loads at most $F / n \le U / n$. We round it using $R_0$
Poisson-thinning rounds with $t = U^{-70} / 100$ and
$R_0 = \lceil (70 \ln U) / t \rceil \le U^{71}$. In each round pad
loads to $1$ by dummy singletons, draw independent Poisson counts of
mean $t w_e$, keep real hyperedges with count $1$ and no intersecting
arrival, delete touched tokens, multiply surviving real weights by
$e^{(k - 1)t}$, and divide each surviving real hyperedge weight by
$\prod_{x \in e} \max(1, L_x)$. Since $13 R_0 t \le 910 \ln U + 13 t$
and $n \ge U^{2000}$, real pair loads stay below
$\lambda = U^{-1088}$ throughout. Conditional on a token $v$ surviving,
its expected grown load is at most $e^{100 t \lambda}$, and toggling
any arrival on $e \not\ni v$ alters the load by at most
$2 \sum_{y \in e} \rho(v, y) \le 28 \lambda$, where $\rho(v,y)$
is the pair load before the round. The probability-weighted sum of
these bounds is at most $28t$, giving variance at most $784t\lambda$
and $\E[(L_v - 1)_+] \le 10^3 \sqrt{\lambda}$. Hence expected trimming
loss per round is at most $10^4 n \sqrt{\lambda}$. Starting from
initial real weight $A_0$ (with $k A_0 \le 10 n$), summing the expected
gain bound $t e^{-kt} A$ across $R_0$ rounds gives an expected number
of matched hyperedges at least
$(1 - 2 U^{-70}) A_0 - 10^4 R_0^2 n \sqrt{\lambda}$,
leaving fewer than $U^{-68} n$ tokens of $V \setminus W$ uncovered in
expectation.

Fix a matching on $V \setminus W$ leaving at most $U^{-68} n$ uncovered
tokens. Since both $V$ and $W$ are balanced, the uncovered set
$U_{\mathrm{unc}}$ is balanced. For each token of $U_{\mathrm{unc}}$,
pick a pairwise disjoint companion set lying entirely in $Q$ (available
because $U^{-60} n \gg 14 U^{-68} n$), and let $D_Q \subset Q$ be the
union of these companion sets. Subtracting $U_{\mathrm{unc}}$ from the
new legal hyperedges shows that $D_Q$ is balanced, with hyperedge
multiplicity at most $14 U^{-68} n < \ell$. Pad $D_Q$ to multiplicity
$\ell$ by adjoining disjoint legal hyperedges lying in $Q$ (at most
$14 \ell < U^{-60} n$ tokens of $Q$ are used in all). By Step~4,
$W \setminus D_Q$ partitions into legal hyperedges, completing the
tiling of $V$.
\end{proof}

\section{Exact completion of seven-edge paths with a shared inventory}\label{sec:paths}

We now apply \cref{lem:reserve} to establish the exact seven-edge path
completion theorem on a single shared integer inventory, needed in
\cref{sec:sparse-parents}.

Fix constants
\[
  q = 10^{-100}, \qquad H = (10^{12} / q)^{100}, \qquad p = q / 10^8,
\]
and let $n$ be sufficiently large in terms of $q$ and $H$. Set
$L = 2n - 1$, $M = \lfloor 1.45 n \rfloor$, and $o = \lfloor 0.70 n \rfloor$,
and define the physical integer supports
\begin{equation}\label{eq:path-supports}
\begin{aligned}
  I &= o + [-0.25 M, 0.25 M], \qquad
  C = o + [-0.02 M, 0.02 M], \\
  D &= 2o + [-0.38 M, 0.38 M].
\end{aligned}
\end{equation}
In units of $n$ (to within $O(1/n)$), $I \approx [0.3375 n, 1.0625 n]$,
$C \approx [0.671 n, 0.729 n]$, and $D \approx [0.849 n, 1.951 n]$. In
particular, $C \cap D = \varnothing$, while $I \cap D$ contains the
overlap interval $J = [0.86 n, 1.05 n]$.

Define a comparison law $\nu$ on $8$-tuples
$(a_0, x_1, \dots, x_6, a_7)$ in $C \times I^6 \times C$ by choosing
$a_0, a_7$ independently uniform in $C$ and independently taking
$(x_1, \dots, x_6)$ uniformly from
\[
  \Omega = \bigl\{(x_1, \dots, x_6) \in I^6 :
    x_i + x_{i + 1} \in D \text{ for } 1 \le i \le 5\bigr\}.
\]
The two outer sums $a_0 + x_1$ and $x_6 + a_7$ automatically lie in
$D$. Let $e_x, p_x, d_x$ denote $q M$ times the expected multiplicities
under $\nu$ of $x$ as an end-vertex label ($a_0, a_7$), an interior
label ($x_1, \dots, x_6$), and an edge sum ($a_0 + x_1, x_1 + x_2,
\dots, x_6 + a_7$), respectively. Sample random disjoint pools
$A_0, P_0, S_0 \subseteq [1, L]$ by making one independent categorical
choice at each integer $x \in [1, L]$, placing $x$ into $A_0, P_0, S_0$
with respective probabilities $e_x, p_x, d_x$, and leaving $x$
\emph{ordinary} otherwise.

\begin{lemma}[Shared-inventory seven-edge path lemma]\label{lem:paths}
With probability tending to $1$ as $n \to \infty$, the following holds
simultaneously for all pairwise disjoint edited pools
$A \subseteq C$, $P \subseteq I$, $S \subseteq D$ differing from
$A_0, P_0, S_0$ in at most $H^{-10000} M$ elements per pool: whenever
for some integer $t \ge 1$ we have
\begin{equation}\label{eq:path-balance}
  |A| = 2t, \qquad |P| = 6t, \qquad |S| = 7t, \qquad
  \sum_{s \in S} s = \sum_{a \in A} a + 2 \sum_{x \in P} x,
\end{equation}
and for every pairing of $A$ into $t$ pairs, the $t$ pairs can be
joined by seven-edge paths whose interior vertex labels partition $P$
and whose edge sums partition $S$.
\end{lemma}

\begin{proof}
We work simultaneously in physical coordinates (when comparing labels
with sums for disjointness on $[1, L]$) and in translated coordinates
$\tilde{x} = x - o$ for labels and $\tilde{s} = s - 2o$ for edge sums
(where $\tilde{I} = [-0.25 M, 0.25 M]$, $\tilde{C} = [-0.02 M, 0.02 M]$,
$\tilde{D} = [-0.38 M, 0.38 M]$, and~\eqref{eq:path-balance} is
preserved because $2 \cdot 7t = 2t + 2 \cdot 6t$). We invoke
\cref{lem:reserve} with size parameter $M$ and $F = H^{200}$, where
tokens consist of:
\begin{itemize}
\item the $t$ prescribed end-vertex pairs (oriented once and for all),
with token value $\tilde{a}_0 + \tilde{a}_7$;
\item the interior labels $x \in P$, with token value $2 \tilde{x}$;
\item the edge sums $s \in S$, with token value $-\tilde{s}$.
\end{itemize}
Every legal path hyperedge uses $1$ pair token, $6$ distinct interior
tokens from $P$, and $7$ distinct sum tokens from $S$ (each physical
integer appearing at most once across $A \cup P \cup S$ because the
edited pools are disjoint), has size $k = 14$, and has total token
value zero. Index paths by their oriented interior tuples. Repeated
incidence columns may be merged by adding the weights and keeping
a representative path. Allow cumulative edits up to $z M$ per pool with
$z \le 10 / F$, covering both initial edits and reserve deletion.

\paragraph{Step 1: Simultaneous concentration event.}

Restricting $\Omega$ to $(o + [-0.19 M, 0.19 M])^6$ gives
$|\Omega| \ge M^6 / 500$. On their respective supports $C, I, D$, the
probabilities $e_x, p_x, d_x$ lie in $[p, 10^4 q]$: for an interior pin
fix five other coordinates in $o + [-0.08 M, 0.08 M]$; for an internal
sum pin $s$ choose its first label in $I \cap (s - I)$ (length at least
$0.119 M$) and four others in $o + [-0.08 M, 0.08 M]$; upper bounds
follow by fixing a slot and all but one interior coordinate; and
$e_x = 2 q M / |C|$. In particular, $e_x + p_x + d_x \le 3 \cdot 10^4 q
< 1$, so the categorical draw at each $x \in [1, L]$ is well-defined.

Consider each list used below with $1\le b\le6$ free integer
coordinates, each taking at most $M$ possible values. We test at
most $20$ distinct nonconstant affine expressions for membership in
$A_0,P_0,S_0$, restricting to tuples where each test lies in the
support of its role. Discard tuples where two tested physical sites
coincide, including a label coinciding with a sum. Any nonidentity affine equation
eliminates at most $2 M^{b - 1}$ tuples; whenever at least
$10^{-20} M^b$ collision-free tuples remain, the tested physical sites
are distinct per tuple, so their categorical probabilities multiply to
at least $p^{20}$. Because there are fewer than $3M$ independent
physical-integer trials and changing one trial alters any normalised
count by at most $100 / M$, bounded differences gives deviation below
$H^{-10000}$ with failure probability at most
$2 \exp(-M H^{-20002} / 2)$. Taking a union bound over all fewer than
$M^{100}$ lists needed below (each specifying at most two end-vertex
pairs, up to four other numerical pins or offsets, slots, and a finite
construction type), together with the three pool sizes divided by $M$,
all tests hold simultaneously with probability at least $1 - M^{-5}$.
After edits and avoiding at most $10 M / F + 10^{18}$ forbidden tokens,
every such list retains at least $M^b / H$ valid choices. The same
bound applies to single-variable $S_0$-lists on intervals of length at
least $0.0007 M$ and two- or three-translate $S_0$-lists on intervals
of length $0.001 M$. In particular, $|t - q M| \le (z + H^{-10000}) M$
independently of the pairing.

\paragraph{Step 2: Initial fractional weights and end-slot loads.}

Assign each legal seven-edge path $R$ with interior labels
$x_1, \dots, x_6$ and edge sums $s_0, \dots, s_6$ the weight
\[
  w_R = \frac{1}{|\Omega| \prod_{i = 1}^{6} p_{x_i} \prod_{j = 0}^{6} d_{s_j}}
  \in [M^{-6},\, H M^{-6}].
\]
Every token belongs to at most $20 M^6$ legal paths, and every pair of
distinct tokens belongs to at most $10^3 M^5$ legal paths: at a fixed
end-vertex pair, two nonproportional numerical pins fix two coordinates
(sum over at most $M$ pairs), while the only proportional numerical
pins are an outer sum and its adjacent interior label, which uniquely
determine the end-vertex and hence its pair.

We verify that every token load differs from $1$ by at most
\begin{equation}\label{eq:path-delta}
  \Delta = H^4 \bigl(z + H^{-10000}\bigr),
\end{equation}
uniformly over all pairings of $A$. Fix an end-vertex pair
$(a_0, a_7)$, and prescribe either no pin, one interior pin in a fixed
slot, or one sum pin in a fixed slot. Omit the indicators and
reciprocal probabilities of all forced entries (the pin itself, plus
the adjacent outer sum or interior label when the pin is at an outer
slot $x_1, x_6, s_0, s_6$). With $b \in \{5, 6\}$ free coordinates,
check that no unforced cross-equality between physical labels and
physical sums is an identity:
\begin{itemize}
\item With no pin, every internal sum involves two free variables, and
each outer sum differs from its adjacent label by a positive end-vertex
label $a_0$ or $a_7$.
\item With one interior label or one outer sum pinned, each affected
sum is either forced or differs from its remaining free label by a
positive fixed label.
\item With an internal sum $s$ pinned, its two incident labels are
$x$ and $s - x$; every other edge sum incident with either involves a
second free variable or a positive end-vertex label.
\end{itemize}
Collisions within a category likewise cost $O(M^{b - 1})$ tuples
(noting that at a fixed pair the seven sums have only their alternating
sum relation, and two sums cannot become identical under one interior
pin because $A, P$ are disjoint). For a fixed pair, sum over
collision-free tuples the product of indicators divided by their
respective probabilities for the unforced entries, and normalise by
$M^{6-b}/|\Omega|$. The expected product is $1$ by independence.
Changing one physical trial affects the normalised sum by at most
$10^5p^{-13}/M < H/M$. Bounded differences and the same union bound
give simultaneous error at most $H^{-10000}$ for large $M$, with at
most $3Hz$ further change from edits. Before restoring the forced
entries the errors in the original weights are thus bounded by
$(H^{-10000}+3Hz) M^{b-6}$ per fixed pair.

For a pair token, the unpinned sum yields load $1 + O(\Delta)$. For
internal slots (having no second forced entry), multiplying by the
number of pairs $t$ gives the corresponding terms in $p_x$ or $d_s$
up to replacing $qM$ by $t$. After division by the pin probability
this replacement costs at most $(z+H^{-10000})/q$ in total.
For the two boundary slots combined, let $m_x = \Prb_\Omega(x_1 = x)
= \Prb_\Omega(x_6 = x)$ (zero off $I$). Before dividing by the pin
probability, and up to the preceding concentration and collision
errors, the contributions for an interior pin $x$ and an outer sum
pin $s$ are respectively
\[
  \sum_{a \in C} \ind_A(a)\, m_x\, \frac{\ind_S(a + x)}{d_{a + x}},
  \qquad
  \sum_{\substack{a \in C \\ x = s - a \in I}}
    \ind_A(a)\, m_x\, \frac{\ind_P(x)}{p_x}.
\]
Because every end-vertex in $A$ appears in exactly one pair, these sums
do not depend on the pairing. In the first sum $a \neq a + x$ since
$x > 0$; in the second, the sole conflict $a = s - a$ occurs at most
once (changing the expectation by at most $m_x \le 500 / M$). Elsewhere
the indicators test distinct physical integers and concentrate by
bounded differences (at most two summands per integer), proving~\eqref{eq:path-delta}.

Consequently every token lies in at least $M^6 / (2 H)$ legal paths,
and greedy selection using the pair bound $10^3 M^5$ yields at least
$M / F$ disjoint companion sets per token and at least $M / F$ disjoint
whole paths. The two-translate $S_0$-lists provide at least $M / F$
disjoint sum pairs at every difference $1 \le h \le M / 100$. This
verifies conditions~(i) and~(ii) of \cref{lem:reserve}.

\paragraph{Step 3: Balanced switches.}

\emph{Two opposite increments.}
Let $0 < |h| \le 0.02 M$, and let $t, t + h, r, r + h \in S$ be four
distinct sum tokens with $|r - 2o| \le 0.04 M$. For a free end-vertex
pair $(A_*, B_*)$ and free parameters $(x, z, y)$, set
$a = t - x$ and $b' = r - x$, and compare the two interior tuples
\[
  (a,\ x,\ z,\ x + h,\ b',\ y)
  \qquad\text{and}\qquad
  (a,\ x + h,\ z,\ x,\ b',\ y).
\]
Their edge sums agree on the five shared sums
$A_* + a$, $x + z$, $x + h + z$, $b' + y$, $y + B_*$, while the two
exceptional sums exchange $\{t, r + h\}$ for $\{t + h, r\}$. Restrict
$x$ so that $x, x + h, a, b' \in I$ (an interval of length at least
$0.08 M - 2$, as the four centres $o, o - h, t - o, r - o$ have
diameter at most $0.42 M$), and restrict $z, y \in o + [-0.05 M, 0.05 M]$
so that all five shared sums lie in $D$. Check cross-equalities between
physical labels and shared sums:
\begin{itemize}
\item $A_* + a = A_* + t - x$ could equal $b' = r - x$ identically only
if $r - t = A_*$, impossible because $r - t \le (2o + 0.04 M) -
(2o - 0.38 M) = 0.42 M < \min C$;
\item $y + B_*$ differs from $y$ by the positive offset $B_*$;
\item every other shared sum contains two independent free variables;
\item the four pinned sums are constants compared with nonconstant
label forms.
\end{itemize}
All six interior labels and five shared sums are nonconstant and
pairwise distinct as affine forms in $(x, z, y)$. By Step~1, each
available pair $(A_*, B_*)$ yields at least $M^3 / H$ common
completions (and at least $M^4 / H^2$ over all free pairs).

\emph{Arbitrary balanced sets of sum tokens.}
Given disjoint sets $Y, Z \subset S$ of equal size at most
$3 \cdot 10^8$ and equal sum, pair their elements arbitrarily as
$u \to v$. Subdivide each jump with $|v - u| > 0.01 M$ into
$l = \lceil |v - u| / (0.008 M) \rceil \le 95$ steps using fresh
intermediate tokens of $S$ within $0.0005 M$ of the linear
interpolation points (Step~1); each intermediate token is used
once in either global state. Order the resulting signed increments
$h_1, \dots, h_m$ ($|h_i| \le 0.01 M$, $\sum h_i = 0$) by always
picking a step opposing the sign of the current partial sum
$p_{i - 1}$, so $|p_i| \le 0.01 M$ and $p_0 = p_m = 0$. For each
nonzero $p_i$, pick a fresh pair of central tokens in $S$ at
displacement $p_i$, used with orientation $-p_i$ at step $i$ and
$+p_i$ at step $i + 1$. Step $i$ now has $l_i \in \{2, 3\}$ nonzero
displacements $g_1, \dots, g_{l_i}$ summing to $0$ on distinct tokens;
pick a fresh cyclic list of $l_i$ central tokens of $S$ starting in
$2o + [-0.01 M, 0.01 M]$ with successive increments
$-g_1, \dots, -g_{l_i}$ (Step~1), and pair each prescribed jump
with the opposite jump on the cycle via a two-increment switch above.
Every auxiliary token is consumed once in each state.

\emph{Pair and interior parts.}
Take any two disjoint sets $X_0,X_1$ of size at most $10^8$ each,
with identical part counts and equal total value. Avoid any prescribed
set of at most $M/F$ other tokens throughout the construction.
Pair their pair tokens arbitrarily and their interior tokens arbitrarily.
To exchange two pair tokens $(A_0, B_0) \to (A_1, B_1)$,
choose six fresh interior labels in $o + [-0.05 M, 0.05 M]$ with all
four outer sums and five shared internal sums in $S$. To exchange two
interior tokens $x \to x'$, pick a fresh pair token, place $x$ (or $x'$)
in interior slot $3$, and choose the other five interior labels in
$o + [-0.05 M, 0.05 M]$ with all four versions of the two adjacent sums
and the five shared sums in $S$. In both cases every free sum either
involves two free variables or differs from its single free label by a
positive fixed label, so Step~1 supplies fresh completions. Let
$L_0, L_1$ be the sets of affected private sums in states $0$ and $1$.
The remaining sum-token switch between $(X_0 \cap S) \cup L_1$ and
$(X_1 \cap S) \cup L_0$ has equal counts and sums on both sides,
of size at most $3 \cdot 10^8$ each. The construction above uses
fewer than $10^{15}$ fresh tokens in total.
This proves condition~(iii) of \cref{lem:reserve}.

\paragraph{Step 4: Approximate affineness and fractional correction.}

Let $y = (f_A, f_P, f_S)$ be any real-valued function on the surviving
balanced token set (after deleting any balanced set of at most
$M / F$ tokens). For each legal path $R$, write
\[
  f(R) = f_A(\text{pair}) + \sum_{x \in R \cap P} f_P(x)
         + \sum_{s \in R \cap S} f_S(s),
  \qquad \Lambda = \sum_{R} |f(R)|.
\]
We show that the $\ell^1$ distance of $y$ from the three-parameter
annihilating subspace
\begin{equation}\label{eq:path-annihilator}
\begin{aligned}
  f_A(a_0, a_7) &= \alpha (\tilde{a}_0 + \tilde{a}_7) - 6\gamma - 7\beta, \\
  f_P(x) &= 2\alpha \tilde{x} + \gamma, \qquad
  f_S(s) = -\alpha \tilde{s} + \beta
\end{aligned}
\end{equation}
is at most $H^{30} \Lambda / M^6$.

Set $T = \lfloor 0.01 M \rfloor$. For $1 \le h \le T$, write
$S_h = \{s : s, s + h \in S\}$, $U_h = S_h \cap (2o + [-0.02 M, 0.02 M])$
(so $|U_h| \ge M / H$), and $\partial_h(s) = f_S(s + h) - f_S(s)$.
By Step~3, for every $t \in S_h$ and $r \in U_h$ with
$\{t, t + h\} \cap \{r, r + h\} = \varnothing$, at least $M^4 / H^2$
pairs of paths differ only in replacing $\{t, r + h\}$ by
$\{t + h, r\}$, giving $|\partial_h(t) - \partial_h(r)| \le
|f(R_1)| + |f(R_2)|$. Each path determines $t, r, h$ from its slots
$2, 4$ and their neighbours up to its state, so summing over $h, t, r$
gives
\[
  \sum_{h = 1}^{T} \sum_{\substack{t \in S_h,\ r \in U_h \\
    \{t, t+h\} \cap \{r, r+h\} = \varnothing}}
    |\partial_h(t) - \partial_h(r)|
  \le \frac{2 H^2 \Lambda}{M^4}.
\]
Bridging the at most three excluded $r \in U_h$ per $t$ via a third
element of $U_h$ multiplies the bound by at most $10$. Letting $g(h)$ be
the mean of $\partial_h$ on $U_h$ (and $g(0) = 0$) gives
\[
  D_* = \sum_{h = 1}^{T} \sum_{t \in S_h} |\partial_h(t) - g(h)|
  \le \frac{H^4 \Lambda}{M^5}.
\]
For $h, k \ge 1$ with $h + k \le T$, there are at least $M / H$ triples
$s, s + h, s + h + k \in S$; telescoping the three increments yields
$J_* = \sum_{h, k \ge 0,\, h + k \le T} |g(h + k) - g(h) - g(k)| \le
3 H D_*$. Choose $R_1 \in [T / 3, T / 2]$ with
$\sum_{0 \le x < R_1} |g(R_1 + x) - g(R_1) - g(x)| \le 10 J_* / T$. On
$\Z / R_1 \Z$, the function $u(x) = g(x) - x g(R_1) / R_1$
($0 \le x < R_1$) has cyclic additive defect sum at most $11 J_*$, so
averaging in the second variable yields $\sum_{x = 0}^{R_1 - 1} |u(x)|
\le 11 J_* / R_1$. Setting $\lambda = g(R_1) / R_1$ and
$c(s) = f_S(s) - \lambda \tilde{s}$ gives
\[
  W_* = \sum_{\substack{s, t \in S \\ 0 < t - s < R_1}} |c(t) - c(s)|
  \le D_* + \frac{11 M J_*}{R_1} \le H^2 D_*.
\]
Partitioning $D$ into $1000$ consecutive cells (each containing at
least $M / H$ elements of $S$ and adjacent cells lying within distance
$R_1$) and averaging cell means yields $\beta$ such that, with
$\alpha = -\lambda$,
\[
  \sum_{s \in S} |f_S(s) - (-\alpha \tilde{s} + \beta)|
  \le \frac{H^9 \Lambda}{M^6}.
\]

Subtract the instance of~\eqref{eq:path-annihilator} with $\gamma = 0$
and discard the remaining sum component; by the single-token path bound
$20 M^6$, the new sum of absolute path scores is at most
$\Lambda_1 \le H^{11} \Lambda$. Let $B_1$ be the resulting interior
function. For any distinct $x, x' \in P$, the interior-exchange
construction of Step~3 yields at least $M^6 / H^2$ path pairs
whose score difference is $B_1(x) - B_1(x')$, with each path used at
most $2 M$ times; hence $\sum_{x, x' \in P} |B_1(x) - B_1(x')| \le
2 H^2 \Lambda_1 / M^5$, and taking $\gamma$ to be the mean of $B_1$ on
$P$ gives $\sum_{x \in P} |B_1(x) - \gamma| \le H^{15} \Lambda / M^6$.
Subtracting~\eqref{eq:path-annihilator} at $(0, 0, \gamma)$ and
discarding the interior component leaves total score at most
$H^{17} \Lambda$, and since every pair token lies in at least
$M^6 / (2 H)$ legal paths, the remaining pair function has $\ell^1$
norm at most $H^{19} \Lambda / M^6$. Summing the three errors yields
the claimed bound $H^{30} \Lambda / M^6$.

Let $\mathcal{M}$ be the token-by-path incidence matrix, $w$ the weight
vector of Step~2, and $r = \mathbf{1} - \mathcal{M} w$. Because
the surviving inventory is balanced, $r$ annihilates every vector
of the form~\eqref{eq:path-annihilator}, so by~\eqref{eq:path-delta},
\[
  |\langle y, r \rangle|
  \le \Delta H^{30} M^{-6} \|\mathcal{M}^{\mathsf{T}} y\|_1
  \qquad \text{for every } y.
\]
By convex separation of the image under $\mathcal{M}$ of the closed box
$[-\Delta H^{30} M^{-6}, \Delta H^{30} M^{-6}]^{\mathcal{R}}$, there
exists $v$ with $\mathcal{M} v = r$ and
$\|v\|_\infty \le \Delta H^{30} M^{-6}$. Since $\Delta H^{30} < 1/2$,
the corrected weights $w + v$ are strictly positive with maximum at
most $2 H M^{-6}$ and pair loads at most $2000 H / M < F / M$. This
establishes condition~(iv) of \cref{lem:reserve}. Applying
\cref{lem:reserve} completes the proof of \cref{lem:paths}.
\end{proof}

\section{Trees with few distinct leaf parents}\label{sec:sparse-parents}

We first record two elementary lemmas for detaching excess leaves and
prescribing small odd labels on a forest, then combine them with
\cref{lem:matching,lem:paths} to resolve the sparse-parent regime.

\begin{lemma}[Odd-difference interval pairing]\label{lem:odd-interval}
Let $h \ge 1$ and let $a_1, \dots, a_h \ge 2$ be integers. One can
choose integers $a'_i \in \{a_i - 2, a_i - 1, a_i\}$ ($1 \le i \le h$)
such that an interval of $2 \sum_{i = 1}^{h} a'_i$ consecutive integers
(starting at any prescribed integer) partitions into disjoint pairs
using difference $2i - 1$ exactly $a'_i$ times.
\end{lemma}

\begin{proof}
Set aside two copies of each odd difference $2i - 1$. Process the
remaining $a_i - 2$ copies in nondecreasing order of difference: for a
copy of $d$, pair the least unused positive integer $z$ with $z + d$.
The upper ends increase strictly, avoiding collisions. If no pair is
placed, take $a'_i = 0$ and the empty interval. Otherwise let $z$ be
the last lower end used and let $M$ be the largest occupied integer
rounded up to an even integer; then every unoccupied integer in
$[1, M]$ lies in $[z + 1, M]$, which has length at most $2h$. Since $M$
is even and every placed pair uses one odd and one even integer, the
unoccupied integers in $[z + 1, M]$ contain equal numbers of odd and
even elements. List the odd holes in increasing order and the even
holes in decreasing order, and pair corresponding entries. Their signed
differences strictly increase, so each absolute difference occurs at
most twice and is a positive odd integer at most $2h - 1$. Spend the
reserved copies on exactly these pairs, discard unused reserved copies,
and translate to the desired starting point.
\end{proof}

\begin{lemma}[Prescribing odd labels in a forest]\label{lem:odd-forest}
Let $F$ be a forest on $r \ge 1$ vertices with $h$ designated vertices.
There is an injective labelling $f \colon V(F) \to [1, 12r]$ by
positive odd integers such that the designated vertices receive
$1, 3, \dots, 2h - 1$ (in a breadth-first order of $F$) and all edge
sums are distinct.
\end{lemma}

\begin{proof}
Root each component of $F$, add a temporary common parent of all roots,
and order $V(F)$ by breadth-first search enqueuing siblings
consecutively; then delete the temporary parent. When the edges of $F$
are ordered by their child, their parents are nondecreasing in this
vertex order.

Assign the $h$ designated vertices the odd integers
$1, 3, \dots, 2h - 1$ in their relative breadth-first order. Assign the
remaining $r - h$ undesignated vertices in breadth-first order using
strictly increasing odd integers starting at $8r + 1$, with the
following skip rule: when placing an undesignated vertex $v$ whose
parent $u$ is designated, skip any odd trial $t$ for which $t + f(u)$
equals the sum $f(w) + f(c)$ of an edge from an earlier undesignated
vertex $w$ to a designated child $c$. Over all such steps, both $t$
strictly increases and $f(u)$ is nondecreasing (by the breadth-first
parent order), so $t + f(u)$ strictly increases and each earlier edge
causes at most one skip. Hence at most $r - 1$ skips occur, and every
label is at most $(8r + 1) + 2(r - h - 1 + r - 1) < 12r$.

Every label is odd and every edge sum is even. Edges with two
designated end-vertices have sums below $4r$ (distinct by the parent
order); edges with two undesignated end-vertices have sums above $16r$
(likewise distinct); and mixed edges have sums in $(8r, 14r)$, disjoint
from both other ranges. Within mixed edges, each orientation
(designated parent vs.\ designated child) has strictly increasing sums
by the parent order. Two opposite-orientation mixed edges at the same
undesignated vertex have distinct sums by injectivity; an earlier
undesignated vertex $v$ with designated parent $u$ and a later
undesignated vertex $w > v$ with designated child $c$ satisfy
$\operatorname{depth}(u) = \operatorname{depth}(v) - 1 <
\operatorname{depth}(w) + 1 = \operatorname{depth}(c)$ and hence
$u < c$ in breadth-first order, so both coordinates are strictly
smaller; and the remaining cross-orientation collision is prevented by
the skip rule.
\end{proof}

\begin{theorem}\label{thm:sparse-parents}
There exist absolute constants $\varepsilon > 0$ and $I_0$ such that
every tree $T$ with $I \ge I_0$ non-leaves and at most $k \le \varepsilon I$
distinct leaf parents admits an SSA labelling.
\end{theorem}

\begin{proof}
Set
\begin{align*}
  q &= 10^{-100}, \qquad H = (10^{12} / q)^{100}, \\
  p &= q / 10^8, \qquad b = H^{30000}, \qquad \delta = b^{-4},
\end{align*}
and take $\varepsilon = \delta / 4$ and $I_0$ sufficiently large in
terms of these constants.

\paragraph{Step 1: Reduction to a sparse-leaf tree $T'$ with prescribed
odd parent labels.}
Call a leaf parent $v$ of $T$ \emph{active} if $q_v \ge 4$, and let $h$
be the number of active parents. Keep two leaves at each active parent
and set aside its remaining $a_v = q_v - 2 \ge 2$ leaves provisionally;
keep all leaves at inactive parents. Since $I \ge I_0 \ge 2$, every
active parent has at least one non-leaf neighbour and hence degree at
least $3$ in the provisionally retained tree, regardless of how many
provisional leaves are returned. Let $F_0$ be the induced forest on the
non-leaves of degree at least $3$ in the provisionally retained tree,
and fix a breadth-first order of $F_0$ as in \cref{lem:odd-forest}
designating the $h$ active parents so that the $i$-th active parent is
assigned target label $2i - 1$.

If $h \ge 1$, apply \cref{lem:odd-interval} to the counts $a_v$ in this
order, deleting the leaves whose pairs are used in the resulting
interval partition (recording their parent and pair) and returning all
unused provisional leaves (at most two per active parent) to the tree.
Let $T'$ be the resulting reduced tree; it has $I$ non-leaves and
$\ell \le 4k$ leaves. Write $n = |V(T')| = I + \ell$ and $L = 2n - 1$;
then $n \ge I \ge I_0$ and $\ell \le 4 \varepsilon I \le \delta n$.

It suffices to construct an SSA labelling $f \colon V(T') \sqcup E(T')
\to [1, L]$ assigning label $2i - 1$ to the $i$-th active parent
($1 \le i \le h$). Indeed, translating the odd-difference interval from
\cref{lem:odd-interval} to start at $2n$ and giving each deleted leaf
the lower entry of its pair (with edge sum equal to the upper entry)
extends $f$ to an SSA labelling of $T$.

\paragraph{Step 2: Skeleton labelling and long degree-$2$ blocks.}
Let $U_{\mathrm{sk}} = \{v \in V(T') : \deg_{T'}(v) \neq 2\}$ be the
\emph{skeleton} of $T'$; then $|U_{\mathrm{sk}}| \le 2\ell - 2$. Remove
one leaf $w_0$ of $T'$ from $U_{\mathrm{sk}}$ to be labelled last
(note $w_0$ is not an active parent). Extend the breadth-first forest
order of $F_0$ to the induced forest on $U_{\mathrm{sk}} \setminus
\{w_0\}$ by keeping the same component roots on $F_0$, attaching each
new leaf adjacent to $F_0$ after its parent's existing children, and
placing all remaining isolated leaves after existing roots; the
restriction to $F_0$ preserves the active-parent order. Apply
\cref{lem:odd-forest} to label $U_{\mathrm{sk}} \setminus \{w_0\}$ by
distinct odd integers at most $12(2\ell - 2) < 24\ell < 0.01 n$, with
all induced edge sums even and below $0.02 n$, and with the $h$ active
parents receiving $1, 3, \dots, 2h - 1$.

Finally, assign $w_0$ a label in $(0.68 n, 0.72 n)$ satisfying the
congruence
\begin{equation}\label{eq:sparse-mod3}
  \sum_{v \in U_{\mathrm{sk}}} (\deg_{T'}(v) - 2) f(v)
  \equiv n L \pmod{3}.
\end{equation}
Because $\deg_{T'}(w_0) - 2 = -1$, every residue modulo $3$ is
available in $(0.68 n, 0.72 n)$, and both $f(w_0)$ and its possible
edge sum with a skeleton neighbour exceed $0.68 n$, avoiding all
earlier labels and sums.

Along the at most $2\ell - 3$ maximal paths of degree-$2$ vertices of
$T'$, cut disjoint \emph{blocks} of $b$ consecutive vertices, leaving
at least $4$ vertices at both ends of every chain and between
consecutive blocks: a chain of length $l$ receives
$\lfloor (l - 4)_+ / (b + 4) \rfloor$ blocks. Since at most
$b + 8 + 4 l / b$ vertices per chain remain outside blocks, the total
number $N$ of block vertices satisfies $N \ge n - 5n / b$, with at
least two vertices outside the blocks.

On each block, sample a vertex labelling from the stationary Markov
chain generated by the uniform ordered pair $(x, y) \in [1, L]^2$ with
$x + y \le L$: the initial vertex has marginal $u_x$, and from $x\in[1,L-1]$ the
next vertex is uniform on $[1, L - x]$. For every $x \in [1, L]$, the
vertex and edge-sum marginals are
\[
  u_x = \frac{2(L - x)}{L(L - 1)}, \qquad
  v_x = \frac{2(x - 1)}{L(L - 1)},
\]
satisfying $u_x + v_x = 2 / L$. Hence the combined expected demand at
any integer $x \in [1, L]$ across all $N / b$ blocks is
\begin{equation}\label{eq:sparse-demand}
  N u_x + (N - N / b) v_x \le \frac{2 N}{L} \le 1.
\end{equation}

Inside positions $3, \dots, b - 2$ of each block, fix disjoint
$8$-vertex windows, giving $W \ge n / 10$ windows overall. Let $\mu$ be
the common law of an $8$-vertex window under the Markov chain, and let
$M = \lfloor 1.45 n \rfloor$, $o = \lfloor 0.70 n \rfloor$,
$I, C, D, \nu, e_x, p_x, d_x$ be as in \cref{sec:paths}. Hereafter $I$ denotes the path
interval. On the support
of $\nu$, $\mu$ gives every $8$-tuple probability at least $(3n)^{-8}$
(by the starting marginal and seven transitions), while $\nu$ gives
every tuple at most $10^{10} / n^8$ (restricting interiors to
$[0.65 n, 0.75 n]$). Given a block labelling, independently mark each
window with conditional probability
\[
  \frac{q M}{W}\, \frac{\nu}{\mu} \in [0, 1]
\]
(zero off the support of $\nu$). In a marked window, request its two
end-vertex labels from $A_0$ and omit its six interior vertices and
seven internal edge sums; for all other vertices and edges of the block,
request their physical integers as ordinary sites. Attach a
deterministic block index token to each block. Before discarding bad
configurations, the total expected end-vertex load at $x$ is $e_x$, and
the expected ordinary load at $x$ is the left-hand side
of~\eqref{eq:sparse-demand} minus $e_x + p_x + d_x$, both at most their
availability probabilities in \cref{sec:paths}.

\paragraph{Step 3: Matching the blocks and simultaneous pool properties.}
Discard any block configuration that assigns some vertex a label above
$L - b^{-2} n$, repeats any requested physical integer, or hits an
integer already occupied by the skeleton. The first test costs at most
$2 b^{-3}$ in probability per block, the third costs at most
$20 b \ell / n$, and on configurations passing the first test any
$r \le 4$ prescribed vertex values have probability $O_b(n^{-r})$
(each step given an allowed predecessor has conditional probability at
most $b^2 / n$). Any two distinct requested roles have linear parts of
rank $2$ in their at most $4$ coordinates, so joint point probabilities
are $O_b(n^{-2})$, bounding the repetition test by $O_b(1 / n)$ and all
numerical pair loads across blocks by $O_b(1/n)$. A block index
and a numerical token also have common load $O_b(1/n)$, since
only that block contributes. Thus total loss per block is below $1/b$.

Now draw the disjoint pools $A_0, P_0, S_0$ of \cref{sec:paths}.
Reweight each retained block configuration by the product over all its
requested tokens of the availability indicator divided by its
probability. Because no configuration repeats a physical integer,
reweighted expectations match original weights and each token's
conditional expected load given availability is at most $1$. All
amplification factors are bounded in terms of $b$, and given
availability of a token, toggling another integer's draw changes its
load by $O_b(1 / n)$, giving conditional variance $O_b(1 / n)$ and
expected sum of positive overloads $o(n)$. Trimming each configuration
by dividing by the product over its tokens of $\max(1, \text{load})$
loses $o(n)$ expected score (scoring each configuration by $b$,
counting the omitted interior places of marked windows). The expected
trimmed score is at least $n - 7n / b$ and never exceeds $n$, so with
probability at least $0.9$ it is at least $n - 70 n / b$. Applying
\cref{lem:matching} with parameter $R = b$ to the available tokens
(fewer than $4n$ tokens, hyperedge sizes at most $2b$, pair loads
$O_b(1 / n) \le b^{-6b}$) yields a matching of blocks with total score
at least $n - 71 n / b$.

Simultaneously, the pool draw satisfies the following properties with
probability tending to $1$:
\begin{enumerate}
\item The conclusion of \cref{lem:paths} holds; the sizes
$|A_0|, |P_0|, |S_0|$ differ from $2 q M, 6 q M, 7 q M$ by at most
$n / b$ each; and $|\sum S_0 - \sum A_0 - 2 \sum P_0| \le n^2 / b$
(the signed discrepancy has mean zero by the definition of $\nu$).
\item For any single neighbour label $z \in (0, 1.35 n]$, at least
$p^4 n$ integers $y$ satisfy $y \in P_0$ and $y + z \in S_0$, with
$y / n$ lying in $[0.91, 0.94]$ for $z / n \in (0, 0.3]$, in
$[0.68, 0.72]$ for $z / n \in (0.3, 1.1]$, and in $[0.37, 0.40]$ for
$z / n \in (1.1, 1.35]$. For any one or two distinct neighbour labels
$z_i \in I$, at least $p^4 n$ choices $y \in [0.68 n, 0.72 n] \cap P_0$
have all incident sums $y + z_i \in S_0$. For any one or two distinct
positive neighbour labels $z_i \le 0.94 n$, at least $p^4 n$ choices
$y \in [0.91 n, 0.94 n] \cap P_0$ have all incident sums
$y + z_i \in S_0$.
\item For every $x \in (1.35 n, L]$, there are at least $p^4 n$
disjoint unordered pairs $\{u, v\} \subset P_0$ with $u + v = x$.
\item Inside $J = [0.86 n, 1.05 n] \subset I \cap D$, there are at
least $p^4 n$ members of each of $P_0, S_0$, and for every nonzero
integer $|h| \le 0.05 n$ there are at least $p^4 n$ pairs
$x \in P_0$, $y \in S_0$ in $J$ with $y - x = h$.
\end{enumerate}
Each test in~(ii)--(iv) has linear supply (for~(iii),
$[0.39 n, 1.05 n] \cap (x - [0.39 n, 1.05 n])$ has length at least
$0.09 n$, giving at least $0.044 n$ disjoint unordered pairs with
$u < x / 2$, and in~(iv) the valid interval has length at least
$0.13 n$), tests distinct physical integers (with probability at least
$p^3$), and
each integer draw affects at most three trials per test; bounded
differences and a union bound over $O(n^2)$ tests prove~(i)--(iv)
simultaneously with the block matching. Fix such an outcome.

\paragraph{Step 4: Filling gaps and absorbing surplus integers.}
At each end of each matched block, if the end vertex label exceeds
$1.35 n$, remove that end vertex and its incident block edge; the new
end label is below $0.65 n$ (as the former sum was at most $L$), and no
marked window is touched. Let $U \le 73 n / b$ be the number of
vertices outside the retained blocks (including the skeleton, excluding
the interiors of marked windows), and let $t$ be the number of retained
marked windows ($2t \le |A_0| \le 2 q M + n / b$). No element of
$P_0 \cup S_0$ has been used by any block, and $n - U - 6t$ block
vertices and $n - U - 7t - c$ block edges are already assigned (where
$c \le n / b$ is the number of retained blocks), so
\[
  13 q M - 2 n / b \le |P_0| + |S_0| \le 13 t + 2 U + c - 1,
\]
whence $|t - q M| \le 20 n / b$.

Every unassigned gap outside the marked windows is a path of degree-$2$
vertices. If a gap touches a retained block, it has at least $4$
vertices; place its two end vertices using the single-neighbour rule
of~(ii) (yielding labels in $I$), and fill all intervening vertices in
order from $[0.68 n, 0.72 n]$ by the central rule of~(ii). If a gap has
both ends in the skeleton (all skeleton labels lie below $0.72 n$),
fill it from one end to the other using the $[0.91 n, 0.94 n]$ list
of~(ii) throughout (at the last vertex both neighbours lie at most
$0.94 n$). Every placement draws new vertex labels from $P_0$ and new
edge sums from $S_0$, spending at most $2 U + c - 1 < 3 U$ integers in
total outside the blocks (since every retained block is separated by at
least $4$ gap vertices, giving $U \ge 4c$).

Exactly $13 t$ integers in $[1, L]$ remain unused, and those outside
$P_0 \cup S_0$ (the \emph{surplus} integers) number at most
$13 |t - q M| + 2 n / b + 3 U \le 500 n / b$. Dedicate one distinct
marked window to each surplus integer $x$:
\begin{itemize}
\item if $x \le 1.35 n$, assign $x$ to interior position $3$, choose
positions $2$ and $4$ by the single-neighbour rule of~(ii) at $x$, and
fill positions $1, 5, 6$ by the central rule of~(ii);
\item if $x > 1.35 n$, realise $x$ as the edge sum between positions
$3$ and $4$ using a pair from~(iii), and fill positions $1, 2, 5, 6$ by
the central rule of~(ii).
\end{itemize}
Across all gap and surplus placements, fewer than $10^4 n / b$ elements
of $P_0 \cup S_0$ are spent, destroying at most $3 \cdot 10^4 n / b
\ll p^4 n$ candidates in any list. All surplus integers are now
occupied.

\paragraph{Step 5: Balancing the pools and finishing.}
Let $t'$ marked windows remain open, let $A$ be the set of their $2t'$
end-vertex labels, and let $P \subseteq P_0$ and $S \subseteq S_0$ be
the remaining unused elements of $P_0$ and $S_0$. Then $|A| = 2t'$,
$|P| + |S| = 13 t'$, $|t' - q M| \le 520 n / b$, and each of $A, P, S$
differs from $A_0, P_0, S_0$ in fewer than $10^4 n / b$ elements. By
reclassifying at most $2 \cdot 10^4 n / b$ elements inside
$J = [0.86 n, 1.05 n]$ between $P$ and $S$, achieve $|P| = 6t'$ and
$|S| = 7t'$.

Consider the discrepancy
\[
  F = \sum_{s \in S} s - \sum_{a \in A} a - 2 \sum_{x \in P} x.
\]
By property~(i) and the edit bounds, $|F| < 10^6 n^2 / b$. Moreover,
$3 \mid F$: the sum of all already occupied integers plus $\sum_{a \in A} a$
equals $\sum_{v \text{ assigned}} (1 + \deg_{T'}(v)) f(v)$ (adding
$\sum_{a \in A} a$ counts each open-window end-vertex once more for its
missing incident edge), and every unassigned vertex has degree $2$, so
subtracting from $\sum_{x = 1}^{L} x = n L$ and applying~\eqref{eq:sparse-mod3}
gives
\[
  \sum_{r \in P \cup S} r - \sum_{a \in A} a
  \equiv n L - \sum_{v \in U_{\mathrm{sk}}} (\deg_{T'}(v) - 2) f(v)
  \equiv 0 \pmod{3},
\]
whence $F = (\sum_{r \in P \cup S} r - \sum_{a \in A} a) - 3 \sum_{x \in P} x
\equiv 0 \pmod{3}$.

Swapping the roles of $x \in P \cap J$ and $y \in S \cap J$ alters $F$
by $-3(y - x)$. Decompose $F / 3$ into at most $10^7 n / b$ nonzero
signed integers of magnitude at most $\lfloor 0.05 n \rfloor$, and for
each increment execute a fresh swap from~(iv) avoiding all previously
edited integers (possible because $10^9 / b < p^4$). The resulting
disjoint pools $A, P, S$ satisfy~\eqref{eq:path-balance} with fewer
than $10^9 n / b < H^{-10000} M$ edits per pool. Applying
\cref{lem:paths} fills all $t'$ open seven-edge paths and yields the
required SSA labelling of $T'$.
\end{proof}

\section{Exact three-part leaf completion and coupled contact sampling}\label{sec:three-part}

In \cref{sec:many-parents} we complete an approximate labelling of a
tree by assigning one leaf at each of $t$ distinguished parents, using
three disjoint pools of integers drawn from $[1, L]$ ($L = 2n - 1$,
$h = \lfloor L / 2 \rfloor = n - 1$). Fix parameters $0 < \alpha < 1$
and $0 < q \le \alpha / 100$, and set
\[
  H = 10^6 / q, \qquad L_{\mathrm{c}} = H^{15}, \qquad
  F = \lceil H^{200} \rceil.
\]
Choose integer centres $a = 0.26 L + O(1)$, $b = 0.35 L + O(1)$,
$c = a + b$, and a common radius $m = 0.23 L + O(1)$ with $N = 2m$, and
define the three physical supports
\[
  I_A = a + [-m, m], \qquad I_B = b + [-m, m], \qquad I_C = c + [-m, m].
\]
In particular, $I_A \subset [1, h]$ and $I_B \cap I_C \supset [0.40 L,
0.56 L]$. For fixed distinct integers $s_j = h - d_j$ ($1 \le j \le J_*$,
$0 \le d_j \le d_*$, with $J_*$ and $d_*$ bounded independently of $n$),
we have $s_j \notin I_A$ for all large $n$. Let $D > d_*$ be a constant
block width independent of $n$.

\subsection{Coupled block sampling of roles and contact pairs}

Partition $[1, h]$ into consecutive intervals $J$ of lengths between
$D$ and $2D$, and pair each interval $J$ with $J + h$ to form one
\emph{trial block} $J \cup (J + h)$ (putting $L$ in a singleton block with no roles or pairs).
A cross-half pair $(x, x + s_j)$ ($1 \le j \le J_*$) \emph{fits} in its
block when $x \in J$ and $x + s_j \in J + h$ (equivalently
$x - d_j \in J$), losing at most $d_* \lfloor h / D \rfloor$ lower
sites per $j$. An adjacent \emph{type-$0$} pair $(x, x + 1)$
\emph{fits} in its block when $x$ and $x + 1$ lie in the same half of
the same block, losing at most $2 \lceil h / D \rceil$ starts. Sampling
is independent across distinct blocks.

Fix one of three \emph{marking regimes} for the role sets
$A_0 \subseteq I_A$, $B_0 \subseteq I_B$, $C_0 \subseteq I_C$:
\begin{enumerate}
\item \emph{Separate-parent regime ($r_0^* = 0$ and all $r_j^* = 0$):}
at each integer $x \in [1, L]$ independently, place $x$ in at most one
of its eligible roles $A_0, B_0, C_0$, each with probability $q$.

\item \emph{Large-contact regime ($r_0^* = 0$, $r_j^* \ge 0$,
$\sum_{j = 1}^{J_*} r_j^* = 1$):} in each trial block independently,
pick a distinguished index $j \in \{1, \dots, J_*\}$ with probability
$r_j^*$, forming a partial matching between lower sites $x \in J \cap I_A$
and fitting upper sites $x + s_j \in J + h$. At each lower site, sample
at most one eligible role ($A, B, C$), each with probability $q$,
independently across lower sites. If a matched lower site $x$ gets role
$A$, reserve the entire distinguished pair $(x, x + s_j)$ and forbid
all roles at $x + s_j$; otherwise draw at most one eligible role
($B$ or $C$, since $x + s_j > h \notin I_A$) at $x + s_j$, each with
probability $q / (1 - q)$. At unmatched upper sites, sample at most one
eligible role, each with probability $q$. Use fresh independent coins
for the upper sites conditional on the lower roles and index.

\item \emph{Type-$0$ regime ($r_0^* = 1$ and all $r_j^* = 0$):} let
$p \in (0, 1/2)$ satisfy $p(1 - p) = q$ (so $q < p < 2q$). On each
half-block independently, draw i.i.d.\ $\operatorname{Bernoulli}(p)$
variables $U_i$ (including one fresh predecessor before the first site
of the half-block). Declare $i \in I_A$ to have role $A$ when $U_i = 1$
and $U_{i - 1} = 0$; this has probability $q$, never assigns $A$ to two
consecutive sites within a half-block, and if $(i, i + 1)$ fits in the half-block, reserves
$i + 1$ for the distinguished pair $(i, i + 1)$. Independently at each
site $z$ that is neither $A$ nor reserved, sample at most one eligible
role $B$ or $C$, each with probability $q$ divided by the unconditional
probability that $z$ is available at this stage (which lies in
$\{1, 1 - q, 1 - 2q\} \ge 1 - 2q$).
\end{enumerate}

In all three regimes, the role sets $A_0, B_0, C_0$ are pairwise
disjoint, every eligible role has exact marginal probability $q$ across
its entire support (with no boundary distortion), and each fitting
distinguished pair $(x, x + s_j)$ ($j \ge 1$) or $(x, x + 1)$ ($j = 0$)
with $x\in I_A$ has exact probability $q r_j^*$ or $q r_0^*$.

Next, given desired nonnegative ordinary pair probabilities
$u_{x, j}$ ($1 \le j \le J_*$, with upper cap $v_j \ge u_{x, j}$) and
$u_{x, 0}$ (with upper cap $2 u_{x, 0} \le v_0$) satisfying
$v_0 + \sum_{j = 1}^{J_*} v_j \le 1 - \alpha$, generate ordinary pair proposals
independently of the role draws within each block as follows: choose
ordinary index $j \in \{0, 1, \dots, J_*\}$ with probability
$v_j / (1 - 10 q)$ (and choose none with the remaining probability).
Ignore indices with $v_j=0$. If index $j \ge 1$ is chosen, propose all fitting pairs $(x, x + s_j)$;
if index $0$ is chosen, pick one of the two alternating matchings of
adjacent pairs $(x, x + 1)$ on each half-block uniformly at random and
propose its pairs. A proposed pair is \emph{eligible} if neither site
has been assigned a role or reserved by a distinguished pair. By a
union bound over the at most three roles and one possible reservation
per site, the unconditional eligibility probability $\pi_{x, j}$ before
the ordinary choice is at least $1 - 8q$. Retain each eligible proposed
pair $(x, x + s_j)$ (or $(x, x + 1)$) with independent probability
$(1 - 10 q) u_{x, j} / (v_j \pi_{x, j}) \in [0, 1]$ (or
$2(1 - 10 q) u_{x, 0} / (v_0 \pi_{x, 0}) \in [0, 1]$ at $j = 0$), so
that every fitting ordinary pair has exact unconditional probability
$u_{x, j}$ (resp.\ $u_{x, 0}$). Declare all remaining free sites in the
block to be \emph{ordinary singletons}.

\begin{proposition}[Contact sampling and surplus lists]\label{prop:contact-sampling}
In the block-sampling model above, all available tokens realised in a
block (distinguished pairs, ordinary pairs, separate $A$-tokens in
Regime~(i), and ordinary singletons) occupy pairwise disjoint subsets
of $[1, L]$. At every physical integer $z \in [1, L]$, the ordinary
singleton availability probability is at least
\begin{align}\label{eq:singleton-avail}
  1 &- q\bigl(\ind_{I_B}(z) + \ind_{I_C}(z)\bigr)
     - q \ind_{I_A}(z)\, \ind_{\{r_0^* = \sum_{j \ge 1} r_j^* = 0\}} \nonumber\\
    &- \sum_{j = 1}^{J_*} \Bigl(u_{z, j}\, \ind_{\{(z, z + s_j) \text{ fits}\}}
       + u_{z - s_j, j}\, \ind_{\{(z - s_j, z) \text{ fits}\}}\Bigr) \nonumber\\
    &- \sum_{j = 1}^{J_*} q r_j^*\Bigl(\ind_{I_A}(z)
       + \ind_{I_A}(z - s_j)\, \ind_{\{(z - s_j, z) \text{ fits}\}}\Bigr) \nonumber\\
    &- u_{z, 0}\, \ind_{\{(z, z + 1) \text{ fits}\}}
     - u_{z - 1, 0}\, \ind_{\{(z - 1, z) \text{ fits}\}} \nonumber\\
    &- q r_0^*\Bigl(\ind_{I_A}(z)
       + \ind_{I_A}(z - 1)\, \ind_{\{(z - 1, z) \text{ fits}\}}\Bigr)
  \ge \alpha - 5q.
\end{align}
Moreover, with probability tending to $1$ as $n \to \infty$, the
initial role sets $A_0, B_0, C_0$ simultaneously satisfy the following
linear-size list properties (with $\Omega_q(L)$ choices each):
\begin{enumerate}
\item For every $z \in [2, 0.6 L] \setminus \{s_1, \dots, s_{J_*}\}$,
there are $\Omega_q(L)$ integers $x \in A_0$ with $x + z \in C_0$.
\item For every $z \in (0.6 L, L]$, there are $\Omega_q(L)$ integers
$x \in A_0$ with $z - x \in B_0$.
\item For every nonzero integer $|h'| \le 0.05 L$, there are
$\Omega_q(L)$ pairs $(x, y) \in B_0 \times C_0$ in $[0.40 L, 0.56 L]$
with $y - x = h'$, and at least $\Omega_q(L)$ members of each of
$B_0, C_0$ in $[0.40 L, 0.56 L]$.
\item For any one or two distinct neighbour labels $z_i \in
[0.24 L, 0.51 L]$, there are $\Omega_q(L)$ integers $y \in
[0.24 L, 0.26 L] \cap B_0$ of either prescribed parity with all sums
$y + z_i \in C_0$; and there are $\Omega_q(L)$ integers
$y \in [0.40 L, 0.41 L] \cap B_0$ of either prescribed parity with
$y + 1 \in C_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Disjointness within a block and~\eqref{eq:singleton-avail} follow
immediately by summing the probabilities of all mutually exclusive
events that can occupy site $z$.

For the list properties~(i)--(iv), condition on the distinguished block
indices in Regime~(ii) (which leaves independent primitive groups of
size $1$ or $2$); in Regime~(i) sites are independent, and in
Regime~(iii) each site's role depends only on at most three consecutive
Bernoulli variables $U_{i - 2}, U_{i - 1}, U_i$ and its own auxiliary
coin (dependence range $2$ inside each half-block). Call a list of at
most $8$ role probes on distinct physical integers \emph{compatible} if
it never requests $A_0$ at a site together with any role at its matched
upper partner $x + s_j$ (in Regime~(ii)) or at $x + 1$ (in Regime~(iii)).
Every compatible list of at most $8$ probes on their supports succeeds
with probability at least $(q / 2)^8$: in Regime~(ii), requesting $B_0$
at a lower site forces absence from $A_0$ and only increases its upper
partner's conditional role probability; in Regime~(iii), imposing
$U_i = 1, U_{i - 1} = 0$ for each $A_0$ probe and $U_i = U_{i - 1} = 0$
for each $B_0$ or $C_0$ probe is consistent across all compatible
distinct sites (yielding probability at least $p(1 - p) = q$ per $A_0$
probe and $(1 - p)^2 q > q / 2$ per $B_0, C_0$ probe).

In~(i), $I_A \cap (I_C - z)$ has length at least $0.1 L$ and the two
probes differ by $z \notin \{1, s_1, \dots, s_{J_*}\}$; in~(ii),
$I_A \cap (z - I_B)$ has length at least $0.06 L$ and the two probes
have opposite slopes (excluding $O(1 + J_*)$ colliding or partner
parameters); in~(iii) and~(iv), no probe requests $A_0$, every test
interval has linear length, and all probes are distinct (in~(iv),
$y + z_i \in [0.48 L, 0.77 L] \subset I_C$ and $y + 1 \in [0.40 L,
0.42 L] \subset I_C$). Because each independent random draw affects at
most a bounded number of parameters per list, McDiarmid's bounded
differences inequality and a union bound over $O(L^2)$ lists establish
(i)--(iv) simultaneously with probability $1 - o(1)$.
\end{proof}

\subsection{Exact three-part completion under coupled sampling}

\begin{theorem}[Exact three-part leaf completion]\label{thm:three-part}
Under any of the three role-sampling regimes~(i)--(iii) of
\cref{prop:contact-sampling}, with probability tending to $1$ as
$n \to \infty$, the following holds simultaneously for all pairwise
disjoint edited pools $A \subseteq I_A$, $B \subseteq I_B$,
$C \subseteq I_C$ differing from $A_0, B_0, C_0$ in at most $N / F$
elements per pool: whenever
\begin{equation}\label{eq:three-part-balance}
  |A| = |B| = |C|, \qquad
  \sum_{x \in A} x + \sum_{y \in B} y = \sum_{z \in C} z, \qquad
  B \cap \{1, s_1, \dots, s_{J_*}\} = \varnothing,
\end{equation}
the pools partition into disjoint triples $(x, y, z) \in A \times B
\times C$ satisfying $x + y = z$.
\end{theorem}

\begin{proof}
Work in signed coordinates
\[
  \tilde{x} = x - a \in [-m, m], \qquad
  \tilde{y} = y - b \in [-m, m], \qquad
  \tilde{z} = c - z \in [-m, m]
\]
for $x \in A$, $y \in B$, $z \in C$, respectively. Since $c = a + b$,
a triple $(x, y, z)$ satisfies $x + y = z$ if and only if
$\tilde{x} + \tilde{y} + \tilde{z} = 0$, and the second condition
of~\eqref{eq:three-part-balance} becomes $\sum \tilde{A} + \sum \tilde{B}
+ \sum \tilde{C} = 0$. We invoke \cref{lem:reserve} with size parameter
$N = 2m$, $k = 3$ (one token from each part per legal triple, token
value equal to its signed coordinate), and parameter $F = \lceil H^{200}
\rceil$. In Regimes~(i) and~(ii), designate part $A$ for displacement
wires; in Regime~(iii) (where adjacent $A$-probes may be incompatible),
designate part $B$ for displacement wires. In Regime~(ii), condition
throughout on the distinguished block indices (all failure bounds below
are uniform over these indices, so the unconditional probability tends
to $1$). Note that ordinary pair sampling occurs afterwards and does
not affect the role event.

\paragraph{Step 1: Fresh-coordinate lists and conditions~(i)--(ii) of
\cref{lem:reserve}.}
For every integer interval $J \subseteq [-m, m]$ of length at least
$N / 10^6$ and every list of at most $8$ distinct affine probes
$\varepsilon_j t + d_j \in D_j$ ($\varepsilon_j \in \{-1, 1\}$,
$D_j \in \{A, B, C\}$) landing in $[-m, m]$ for all $t \in J$, omit
parameters where two probes collide on the same physical integer or
violate compatibility (an $A$-probe paired with a partner at $+s_j$ in
Regime~(ii) or at $+1$ in Regime~(iii)). Whenever at least
$N / (2 \cdot 10^6)$ compatible parameters remain, each succeeds with
probability at least $(q / 2)^8$ (as verified in the proof of
\cref{prop:contact-sampling}), giving mean exceeding
$10^3 N / L_{\mathrm{c}}$. There are fewer than $4N$ independent
draws. In Regime~(iii) group each $U_i$ with its site's auxiliary
coin and include the extra predecessor in the first group of each
half-block. Each draw affects at most $16$ parameters in
Regimes~(i)--(ii) and at most $24$ in Regime~(iii). Thus
McDiarmid's inequality and a union bound over the fewer than $N^{20}$
lists give failure probability below $N^{-20}$. After initial edits and
up to $100 N / F + 10^{16}$ further deletions or forbidden tokens,
every such list retains at least $N / L_{\mathrm{c}}$ valid choices.

Given a token of signed coordinate $x \ge 0$, take a parameter $t$ in
$[-0.16 N, -0.15 N]$ and pair it with $-x - t$ (reflecting for $x < 0$).
This keeps both companion probes in $[-m, m]$ and compatible: at a pinned parent
$x \in A$, the physical difference of the $C$ and $B$ probes is the
physical parent label $a + x \in I_A$ (neither $1$ nor any $s_j$); at a
pinned leaf $y \in B$, the physical difference of the $C$ and $A$
probes equals $b + y$, avoiding $1$ and every $s_j$; at a pinned sum
$z \in C$, the $A$ and $B$ probes have opposite physical slopes, so at
most $O(1 + J_*)$ parameters are excluded. Hence every token has at
least $N / L_{\mathrm{c}} > N / F$ disjoint companion sets, greedy
selection gives at least $N / F$ disjoint whole triples, and choosing
$t \in [-0.02 N, 0.02 N]$ gives at least $N / F$ disjoint pairs at
every displacement $1 \le h' \le N / 100$ in the designated wire part
($A$ in Regimes~(i)--(ii), $B$ in Regime~(iii)). This proves
conditions~(i) and~(ii) of \cref{lem:reserve}.

\paragraph{Step 2: Positive-floor kernel and initial fractional loads.}
On the grid $[-m, m]^3$ with $\tilde{x} + \tilde{y} + \tilde{z} = 0$,
start from the symmetric hexagon weight
\[
  W_0(\tilde{x}, \tilde{y}, \tilde{z})
  = \frac{\max(|\tilde{x}|, |\tilde{y}|, |\tilde{z}|)}{m(m + 1)},
\]
whose sum along every coordinate line is $1$ by \cref{lem:hexagon}.
Set $u = \lfloor m / 4 \rfloor$. For every $(\tilde{x}, \tilde{y})$
with $\max(|\tilde{x}|, |\tilde{y}|, |\tilde{x} + \tilde{y}|) \le
m / 100$, add $1 / (100 m)$ to the weight at each translate by
$\{(0, 0), (u, u), (2u, -u)\}$ and subtract $1 / (100 m)$ at each
translate by $\{(0, u), (u, -u), (2u, 0)\}$. Both offset triples have
identical multisets in $\tilde{x}$, $\tilde{y}$, and
$\tilde{x} + \tilde{y}$, leaving all line sums equal to $1$. The six
shifted patches are pairwise disjoint inside the hexagon, and every
negatively adjusted patch starts at radius at least $u - m / 100$, so
the modified kernel $W$ satisfies
\[
  \frac{1}{200 N} \le W(e) \le \frac{5}{N}
  \qquad \text{for every legal triple } e.
\]

Assign every present triple $e$ weight $W(e) / q^2$. Test each
admissible pin, omitting its own indicator and excluding physical
$B$-pins in $\{1,s_1,\dots,s_{J_*}\}$ by~\eqref{eq:three-part-balance}.
At a pinned $A$ or $B$ the companions differ by the physical label
of the pin, at least $0.03L-O(1)$ and distinct from every $s_j$.
Hence they use independent primitive groups conditional on the indices
in Regime~(ii), and are beyond dependence range in Regime~(iii).
At a pinned $C$ they have opposite physical slopes, so only
$O(1+J_*)$ triples have colliding or dependent companions,
contributing $O((1 + J_*) / (N q^2))$ to the expectation. Changing one
independent random draw affects $O(1)$ triples of weight at most
$5 / (N q^2)$, so bounded differences over at most $6m + 3$ admissible pins yield
deviation at most $1 / F$ with failure probability below $N^{-20}$.
Including initial edits and any balanced reserve deletion of at most
$N / F$ tokens alters at most $16 N / F$ triples per pin, leaving every
surviving token load within $L_{\mathrm{c}} / F$ of $1$.

\paragraph{Step 3: Additive stability and fractional load correction.}
Work deterministically on any surviving balanced pools after deleting a
balanced reserve of at most $N / F$ tokens. For any real function
$f = (f_A, f_B, f_C)$ on the tokens, write $r(e) = |\sum_{v \in e}
f(v)|$, $E = \sum_e r(e)$, and $R(v) = \sum_{e \ni v} r(e)$ (so
$\sum_v R(v) = 3 E$). Call a token $v$ \emph{good} if
$R(v) \le 100 L_{\mathrm{c}} E / N$; at most $3 N / (100 L_{\mathrm{c}})$
tokens are bad. Set $p_0 = \lfloor N / 100 \rfloor$ and
$\Delta_d f_X(x) = f_X(x + d) - f_X(x)$ in signed coordinates.

We establish the approximate-additivity estimate
\begin{equation}\label{eq:three-part-diff}
  |\Delta_d f_X(x) - g(d)|
  \le \frac{L_{\mathrm{c}}}{N}\bigl(R(x) + R(x + d)\bigr)
      + \frac{600 L_{\mathrm{c}}^2 E}{N^2}
\end{equation}
separately for Regimes~(i)--(ii) and for Regime~(iii).
\begin{itemize}
\item \emph{Regimes~(i) and~(ii):} For each $0 < |d| \le p_0$, pick
three distinct good reference pairs $r_i, r_i + d \in A$ with
$|r_i| \le 0.02 N$, and set $g(d) = \Delta_d f_A(r_1)$ (and $g(0) = 0$).
To compare $x, x + d \in X$ with a reference pair $r, r + d \in A$,
pick $r \neq x$ (and additionally $r \neq x + b - a$ when $X = B$), set
$Y = B$ if $X \in \{A, C\}$ and $Y = C$ if $X = B$, let $Z$ (resp.\
$Z'$) be the third part complementing $(X, Y)$ (resp.\ $(A, Y)$), and
probe
\[
  t,\ t + d \in Y, \qquad -x - t - d \in Z, \qquad -r - t - d \in Z'
\]
for $t \in [-0.16 N, -0.15 N]$ when $x \ge 0$ (reflected when $x < 0$).
Check compatibility: for $X = A$, only $B$ and $C$ are probed, with
positive physical differences $a+x,a+x+d,a+r,a+r+d \in I_A$; for $X = B$, the
two $C$ probes exceed the $A$ probe by $b + x, b + x + d \notin \{s_j\}$,
the $B$ and $A$ probes cannot coincide because $r \neq x + b - a$, and
their physical separation is at most $|b - a| + m + 0.02 N < h - d_*$;
for $X = C$, the $A$ probe has opposite physical slope to the $B$ and
$C$ probes ($O(1 + J_*)$ exclusions). Comparing the two triple pairs
$(x, t + d, -x - t - d), (x + d, t, -x - t - d)$ and $(r, t + d, -r - t - d),
(r + d, t, -r - t - d)$ cancels $\Delta_d f_Y(t)$ over at least
$N / L_{\mathrm{c}}$ values of $t$ (each triple occurs at most
once for each of the four pin positions), proving~\eqref{eq:three-part-diff}
for all $0 < |d| \le p_0$ and
all $X \in \{A, B, C\}$ (comparing the extra reference pairs to $r_1$
via $X = A$).

\item \emph{Regime~(iii) (type-$0$ marks):} Take all reference pairs in
$B$: for each $0 < |d| \le p_0$, pick six good reference pairs
$r_i, r_i + d \in B$ with $|r_i| \le 0.02 N$ and starts mutually
separated by at least $2$, and set $g(d) = \Delta_d f_B(r_1)$ and $g(0)=0$. To
compare $x, x + d \in X$ with a reference $r, r + d \in B$, use the
same $t$-intervals and the following part assignments for the four
probes $(t, t + d \in Y,\ -x - t - d \in Z,\ -r - t - d \in Z')$:
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$X$ & $Y$ ($t, t + d$) & $Z$ ($-x - t - d$) & $Z'$ ($-r - t - d$) \\
\midrule
$A$ & $C$ & $B$ & $A$ \\
$B$ & $C$ & $A$ & $A$ \\
$C$ ($|d| \ge 2$) & $A$ & $B$ & $C$ \\
\bottomrule
\end{tabular}
\end{center}
For $X = A$, the physical $B$ and $A$ probes differ by $b - a - x + r$
(exclude the at most three choices of $r$ giving $0, \pm 1$), and the
physical $C$ probes exceed the $A$ probe by $b + r, b + r + d \gg 2$.
For $X = B$, exclude $r$ with $x - r \in \{0, \pm 1\}$; the physical
$C$ probes exceed the $A$ probes by $b + x, b + x + d, b + r, b + r + d
\gg 2$. For $X = C$ and $|d| \ge 2$, the two physical $A$ probes are at
distance $|d| \ge 2$, the physical $C$ probe exceeds them by
$b + r, b + r + d \gg 2$, and the physical $B$ probe has opposite slope
in $t$ ($O(1)$ exclusions). Thus~\eqref{eq:three-part-diff} holds for
all $0 < |d| \le p_0$ when $X \in \{A, B\}$, and for all
$2 \le |d| \le p_0$ when $X = C$ (comparing the extra $B$-references to
$r_1$ via the $X = B$ row).
\end{itemize}

In all three regimes, using good three-term runs $r, r + d, r + d + k$
in the reference part ($A$ in Regimes~(i)--(ii), $B$ in Regime~(iii))
for all $|d|, |k|, |d + k| \le p_0$ (merging coincident probes) telescopes
with~\eqref{eq:three-part-diff} to give
$|g(d + k) - g(d) - g(k)| \le \eta := 3000 L_{\mathrm{c}}^2 E / N^2$.
Setting $\alpha = g(p_0) / p_0$, the function $g(j) - \alpha j$ on
$\Z / p_0 \Z$ has cyclic additive defect at most $2\eta$; averaging
over one residue yields $|g(d) - \alpha d| \le 3\eta$ for all
$|d| \le p_0$.

In each part $X \in \{A, B, C\}$, let $a_X$ be a good anchor lying in
$[-0.01 N, 0.01 N]$, and set $\beta_X = f_X(a_X) - \alpha a_X$. Join
every $x \in X$ to $a_X$ in $200$ steps of magnitude at most $p_0$
through good tokens within $0.0002 N$ of linear interpolation (in
Regime~(iii) with $X = C$, also exclude step sizes $0, \pm 1$ at each
step, including the final step to $a_C$). Summing~\eqref{eq:three-part-diff}
and $|g(d) - \alpha d| \le 3\eta$ gives
\[
  |f_X(x) - \alpha x - \beta_X|
  \le \frac{L_{\mathrm{c}} R(x)}{N}
      + \frac{10^7 L_{\mathrm{c}}^2 E}{N^2},
\]
and summing over all at most $6N$
tokens yields
\[
  \sum_{X \in \{A, B, C\}} \sum_{x \in X}
    |f_X(x) - \alpha x - \beta_X|
  \le \frac{L_{\mathrm{c}}^4 E}{N}.
\]
Because there are at least $N^2 / L_{\mathrm{c}}^2$ legal triples and
each token lies in at most $2N$ triples, summing over all legal triples
gives $|\beta_A + \beta_B + \beta_C| \le 3 L_{\mathrm{c}}^6 E / N^2$.
Let $d_v$ be $1$ minus the initial load at token $v$; its sums over the
three parts are equal (of magnitude at most $2N \|d\|_\infty$) and its
signed moment $\sum_v v d_v$ vanishes. Therefore
\[
  \left|\sum_v d_v f(v)\right|
  \le \frac{7 L_{\mathrm{c}}^6 \|d\|_\infty E}{N}
  \le \frac{7 L_{\mathrm{c}}^7 E}{F N}
  \le \frac{E}{400 N}.
\]
By finite-dimensional convex separation, $d$ lies in the image under
the triple incidence matrix of $[-1 / (400 N), 1 / (400 N)]^{\cE}$.
Adding a preimage to $W(e) / q^2$ yields a strictly positive perfect
fractional matching with maximum weight at most $6 / (q^2 N) < F / N$.
Since any two tokens determine at most one triple, pair loads are also
at most $F / N$, verifying condition~(iv) of \cref{lem:reserve}.

\paragraph{Step 4: Balanced trades and condition~(iii) of \cref{lem:reserve}.}
Given two disjoint sets of terminals (old and new) of size
$t \le 10^8$ per side with identical part counts and equal total signed
value, let $(A', B', C') = (A, B, C)$ in Regimes~(i)--(ii), and
$(A', B', C') = (B, C, A)$ in Regime~(iii). Pair old and new terminals
within each part, and join each transfer $x \to y$ by a $200$-step
chain of fresh tokens within $0.0002 N$ of linear interpolation (giving
$r = 200 t$ nonzero steps of magnitude below $N / 100$). Reorder the
step displacements $h_1, \dots, h_r$ so their running sums satisfy
$|s_i| \le N / 100$. For each $s_i \neq 0$, select fresh tokens
$b_i, b_i + s_i \in B'$ with $b_i \in [0.05 N, 0.06 N]$ (physical $B$
in Regimes~(i)--(ii), physical $C$ in Regime~(iii)), appending
$b_i + s_i \to b_i$ to group $i$ and $b_i \to b_i + s_i$ to group
$i + 1$. Each group now has $k \in \{2, 3\}$ nonzero steps summing to
$0$. Within each group, transfer all steps into $A'$ as follows:
\begin{itemize}
\item For an $A'$-step $x \to x + d$, choose fresh $y, y - d \in B'$
and $z = -x - y \in C'$ with $y \in [-0.16 N, -0.15 N]$ for $x \ge 0$
(reflected for $x < 0$). Use $(x, y, z)$ on the old side and
$(x + d, y - d, z)$ on the new side, replacing the $A'$-step by the
$B'$-step $y - d \to y$.
\item Now every step $x \to x + d$ lies in $B'$ or $C'$. Choose fresh
$w, w + d \in A'$ and $v = -x - w - d$ in the remaining part, using
$w \in [-0.08 N, -0.07 N]$ for $x \ge 0$ (reflected for $x < 0$). Use
$(x, w + d, v)$ on the old side and $(x + d, w, v)$ on the new side,
reducing the step to $w \to w + d$ in $A'$ with $|w|, |w + d| \le
0.09 N$.
\end{itemize}
In Regimes~(i)--(ii), every $A'$-step probes only $B, C$ (with positive
physical separations $a+x,a+x+d$); a $B'$-step probes $A, C$ with physical
separations $b + x, b + x + d \notin \{s_j\}$; and a $C'$-step probes
$A$ and $B$ with opposite physical slopes. In Regime~(iii), an
$A'$-step ($B$-step) probes two physical $C$'s and one $A$ at
separations $b + x, b + x + d \gg 2$; a $B'$-step ($C$-step) probes two
$B$'s and an opposite-slope $A$; and a $C'$-step ($A$-step) probes two
$B$'s and a $C$ at separations $a + x, a + x + d \gg 2$.

Finally, index the $k \in \{2, 3\}$ resulting steps $w_j \to w_j + h_j$
in $A'$ within a group, with local partial sums $p_j = \sum_{i = 1}^{j}
h_i$ ($p_0 = p_k = 0$, distinct $p_0, \dots, p_{k - 1}$ of magnitude at
most $N / 100$). In the second transfer above, also require the
quantities $w_j - p_{j - 1}$ to be distinct (and mutually separated by
at least $2$ in Regime~(iii), excluding at most $6$ choices per step).
Choose a single parameter $u \in [0.20 N, 0.21 N]$ and fresh tokens
\begin{align*}
  u_j &= u - p_j \in B' \quad (0 \le j < k,\ u_k = u_0), \\
  c_j &= -w_j - u_{j - 1} \in C' \quad (1 \le j \le k).
\end{align*}
In Regimes~(i)--(ii), every physical $C$-probe exceeds every physical
$B$-probe by at least $a - 0.11 N > 0$; in Regime~(iii), the physical
$A$-probes $c_j$ are mutually separated by at least $2$ and lie below
every physical $C$-probe $u_j$ by at least $b - 0.11 N > 2$. The two
tilings $(w_j, u_{j - 1}, c_j)_{j = 1}^{k}$ and $(w_j + h_j, u_j,
c_j)_{j = 1}^{k}$ consume every internal token exactly once on each
side. Total internal token count is at most $100 r \le 2 \cdot 10^{12}
< 10^{15}$, proving condition~(iii) of \cref{lem:reserve}.

Applying \cref{lem:reserve} completes the proof of \cref{thm:three-part}.
\end{proof}

\section{Piecewise-affine zero-root distributions}\label{sec:zero-root}

To label components attached to a root $g$ with prescribed label $1$,
each child $X$ of $g$ spends its own label twice in the continuum limit
$[0, 1]$ (as $X$ and as $X + 0$). We balance the first two generations
together by means of an explicit piecewise-affine joint distribution.

Write $U = \Unif[0, 1]$, $B = \Unif[0, \tfrac{1}{2}]$,
and let $T$ be the triangular distribution on $[0, 1]$ with density
$2(1 - t)$. Note that each of $U, B, T$, when added to its
reflection $t \mapsto 1 - t$, equals $2 U$.

\begin{lemma}\label{lem:zero-root}
There exist two probability distributions, Law~$1$ and Law~$2$, on pairs
$(X, Y)$ in the real sum triangle
$\Delta = \{(x, y) \in (0, 1)^2 : x + y < 1\}$ (putting $W = 1 - X - Y$),
sharing the same first marginal $P = \Law(X)$, with the following
properties:
\begin{enumerate}
\item Under Law~$1$,
\[
  2 P + \Law(Y) + \Law(X + Y) = 4 U,
  \qquad \Law(Y) = T.
\]
\item Under Law~$2$,
\[
  \Law(Y) = \Law(W) = \tfrac{1}{3} T + \tfrac{2}{3} B,
\]
and hence $\Law(Y) + \Law(X + Y) = 2 U$.
\item Both Law~$1$ and Law~$2$ contain a continuous component with
joint density at least $1 / 9$ throughout $\Delta$.
\item The common first marginal $P$ has piecewise-affine density $f_P$
bounded above by $49 / 36$, satisfies $f_P(x) \ge 1$ on $(0, 0.55)$,
and its cumulative distribution function satisfies $F_P(x) \ge x$ for
every $x \in [0, 1]$.
\item The densities of $X, Y, W$ under both laws are piecewise affine
on $(0, \tfrac{1}{2})$ and $(\tfrac{1}{2}, 1)$ with only downward jumps
at $\tfrac{1}{2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Work in scaled coordinates $(u, v, w) = 2(X, Y, W)$ on the simplex
$u + v + w = 2$ ($u, v, w > 0$). Express all masses and densities in
units of $1 / 72$. On each of the four open triangular cells cut out by
$i < u < i + 1$, $j < v < j + 1$, $k < w < k + 1$ ($i, j, k \in \{0, 1\}$,
$i + j + k \in \{0, 1\}$), place uniform area measure with total mass
given by the first table below; on the open line segments $p + t d$
($0 < t < 1$), place linear density in $t$ given by the second table
below:
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Cell $(i, j, k)$ & Law~$1$ & Law~$2$ \\
\midrule
$(0, 0, 1)$ & $1$ & $6$ \\
$(0, 0, 0)$ & $1$ & $18$ \\
$(0, 1, 0)$ & $17$ & $6$ \\
$(1, 0, 0)$ & $19$ & $16$ \\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}llrr@{}}
\toprule
Base $p$ & Direction $d$ & Law~$1$ & Law~$2$ \\
\midrule
$(0, 0, 2)$ & $(1, 1, -2)$ & $32 t$ & $0$ \\
$(0, 1, 1)$ & $(2, -1, -1)$ & $28 t$ & $24(1 - t) + 28 t$ \\
$(0, 2, 0)$ & $(1, -2, 1)$ & $8 t$ & $0$ \\
\bottomrule
\end{tabular}
\end{center}
The total masses are $(1 + 1 + 17 + 19) + (16 + 14 + 4) = 72$ in Law~$1$
and $(6 + 18 + 6 + 16) + 26 = 72$ in Law~$2$, so both are probability
measures. Every triangular cell projects onto a triangle of area $1 / 8$
in $(X, Y)$ and carries mass at least $1 / 72$, yielding joint density
at least $(1 / 72) / (1 / 8) = 1 / 9$ throughout $\Delta$, proving~(iii).

On each unit interval $(0, 1)$ and $(1, 2)$, a triangular cell of mass
$m$ contributes marginal density $2m(1 - z)$ when $i + j + k = 1$ and
$2m z$ when $i + j + k = 0$ (in local coordinate $z \in (0, 1)$), while
a segment $p + t d$ traversing a coordinate cell contributes its linear
density divided by $|d_{\mathrm{coord}}|$. Summing cell and segment
contributions gives exact piecewise-affine marginal densities on
$(0, 1)$ and $(1, 2)$, whose left and right interior limits (in units
of $1 / 72$) are as follows:
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Scaled coordinate & Limits on $(0, 1)$ & Limits on $(1, 2)$ \\
\midrule
$u$ (both laws) & $36,\, 49$ & $45,\, 14$ \\
$v$ (Law~$1$) & $72,\, 36$ & $36,\, 0$ \\
$w$ (Law~$1$) & $116,\, 18$ & $10,\, 0$ \\
$v, w$ (Law~$2$) & $72,\, 60$ & $12,\, 0$ \\
\bottomrule
\end{tabular}
\end{center}
Indeed, check each entry directly:
\begin{itemize}
\item For $u$: in Law~$1$, cells $(0, 0, 1)$ and $(0, 1, 0)$ have
$i + j + k = 1$ and contribute $(2 + 34, 0)$ on $(0, 1)$, cell
$(0, 0, 0)$ contributes $(0, 2)$ on $(0, 1)$, and cell $(1, 0, 0)$
contributes $(38, 0)$ on $(1, 2)$; the three segments contribute
$(0, 32)$, $(0, 7)$ on $(0, 1)$ together with $(7, 14)$ on $(1, 2)$,
and $(0, 8)$ on $(0, 1)$, giving $(36, 49)$ on $(0, 1)$ and $(45, 14)$
on $(1, 2)$. In Law~$2$, cells give $(24, 36)$ on $(0, 1)$ and
$(32, 0)$ on $(1, 2)$, and the single segment contributes $(12, 13)$ on
$(0, 1)$ and $(13, 14)$ on $(1, 2)$, giving the identical marginal
$(36, 49)$ on $(0, 1)$ and $(45, 14)$ on $(1, 2)$.
\item For $v$ in Law~$1$: $(0, 0, 1)$ gives $(2, 0)$, $(0, 0, 0)$ gives
$(0, 2)$, $(1, 0, 0)$ gives $(38, 0)$, segment $1$ gives $(0, 32)$,
segment $2$ gives $(28, 0)$ on $(0, 1)$, segment $3$ gives $(4, 2)$ on
$(0, 1)$ and $(2, 0)$ on $(1, 2)$; cell $(0, 1, 0)$ gives $(34, 0)$ on
$(1, 2)$. Totals: $(2 + 38 + 28 + 4, 2 + 32 + 2) = (72, 36)$ on $(0, 1)$
and $(34 + 2, 0) = (36, 0)$ on $(1, 2)$, matching $2(1 - y)$ (law $T$).
\item For $w$ in Law~$1$: $(0, 0, 0)$ gives $(0, 2)$, $(0, 1, 0)$ gives
$(34, 0)$, $(1, 0, 0)$ gives $(38, 0)$, segment $1$ gives $(16, 8)$ on
$(0, 1)$ and $(8, 0)$ on $(1, 2)$, segment $2$ gives $(28, 0)$ on
$(0, 1)$, segment $3$ gives $(0, 8)$ on $(0, 1)$; cell $(0, 0, 1)$
gives $(2, 0)$ on $(1, 2)$. Totals: $(116, 18)$ on $(0, 1)$ and
$(10, 0)$ on $(1, 2)$. Reversing $w$ for $X + Y = 1 - W$ gives
$(0, 10)$ on $(0, 1)$ and $(18, 116)$ on $(1, 2)$; hence
$2(36, 49; 45, 14) + (72, 36; 36, 0) + (0, 10; 18, 116) =
(144, 144; 144, 144)$, which rescales to $4 U$,
proving~(i).
\item For $v, w$ in Law~$2$: the cells and single segment are symmetric
in $(v, w)$; on $(0, 1)$ we get $(12 + 32, 36) + (28, 24) = (72, 60)$,
and on $(1, 2)$ we get $(12, 0)$. Rescaling gives
$\frac{1}{3} T + \frac{2}{3} B$, and $(72, 60; 12, 0) + (0, 12; 60, 72)
= (72, 72; 72, 72)$ rescales to $2 U$, proving~(ii).
\end{itemize}

Rescaling $u = 2X$ multiplies the density by $2$, so $f_P(x)$ runs
affinely from $1$ to $49 / 36$ on $(0, \tfrac{1}{2})$ and from $45 / 36$
to $14 / 36$ on $(\tfrac{1}{2}, 1)$. In particular, $f_P \le 49 / 36$,
$f_P(x) \ge 1$ on $(0, 0.55)$, and $F_P(x) \ge x$ on $[0, \tfrac{1}{2}]$
(with $F_P(\tfrac{1}{2}) = 85 / 144 > \tfrac{1}{2}$). On
$[\tfrac{1}{2}, 1]$, $f_P$ is decreasing, so $F_P(x) - x$ is concave
with $F_P(\tfrac{1}{2}) - \tfrac{1}{2} > 0$ and $F_P(1) - 1 = 0$,
whence $F_P(x) \ge x$ for all $x \in [0, 1]$. Inspection of the table
confirms~(v): every coordinate jumps down (or is continuous) at
$\tfrac{1}{2}$.
\end{proof}

\section{Trees with many leaf parents and a prescribed label \texorpdfstring{$1$}{1}}\label{sec:many-parents}

\begin{theorem}\label{thm:root-one}
Fix $0 < \rho < 1 / 10$. For every sufficiently large $n$, every
$n$-vertex tree $T$ with at least $\rho n$ distinct leaf parents and a
specified vertex $g \in V(T)$ having no leaf neighbours admits an SSA
labelling $f \colon V(T) \sqcup E(T) \to [1, 2n - 1]$ with $f(g) = 1$.
\end{theorem}

\begin{proof}
Argue by contradiction along a sequence of counterexample trees of
orders $n \to \infty$, passing to subsequences as needed. Write
$L = 2n - 1$ and $h = \lfloor L / 2 \rfloor = n - 1$. In
\cref{sec:three-part}, set $\alpha = \rho / 5$ and
$q = 10^{-7} \rho$, giving supports $I_A, I_B, I_C$ of common radius
$m = 0.23 L + O(1)$ and $N = 2m$, and completion constants
$H = 10^6 / q$, $L_{\mathrm{c}} = H^{15}$, $F = \lceil H^{200} \rceil$.
Choose fixed constants in the acyclic order
\begin{align*}
  \rho &\to q \to (H, L_{\mathrm{c}}, F) \to \eta \to \tau \to K \\
       &\to (\text{subsequence limits } \lambda_i, J_*, d_*) \to D \to n \to \infty,
\end{align*}
with $\eta > 0$ sufficiently small depending only on $\rho, q, F$ and
the list constants of \cref{prop:contact-sampling}, then $\tau > 0$
with $\tau \ll \eta \rho$, then an integer $K$ with
$1 / K \ll \tau \eta \rho$, and finally a block width $D > d_*$
sufficiently large depending on all preceding constants (still
independent of $n$). Throughout, all $O(\eta) n$ bounds have implied
constants independent of $\eta$.

\paragraph{Step 1: Separator, parity congruence, and marking classes.}

Root $T$ at $g$. Place $g$ (even if $g$ is a leaf) and all vertices of
degree greater than $K$ into an initial separator. In each remaining
component, repeatedly cut off a deepest rooted subtree of order at
least $K$, adding only its root to the separator; each step charges a
disjoint set of at least $K$ vertices. Close the separator under adding
any vertex having two neighbours already in it (each insertion merges
marked components). The resulting separator $S$ has size at most
$7n / K$ and contains no leaves except possibly $g$. Every component
of $T - S$ has order strictly below $K$, every vertex outside $S$ has
at most one neighbour in $S$, and each component $C$ of $T - S$ has a
unique upward edge (\emph{upward contact}) from its root to $S$ and
possibly downward edges (\emph{downward contacts}) from other vertices
of $C$ to $S$ (at most $|S|$ downward contacts in total, and none to
$g$ since $g$ is the root).

We will impose the global parity condition
\begin{equation}\label{eq:many-parity}
  \sum_{v \in V(T)} (1 + \deg_T(v)) f(v) \equiv n L \pmod{2}.
\end{equation}
If any even-degree vertex lies outside $S$, set its component aside
for greedy placement in Step~5 (allowing all greedy parities to be
prescribed after the matching to satisfy~\eqref{eq:many-parity}).
Otherwise every even-degree vertex belongs to $S$; since the number of
even-degree vertices has parity $n \equiv n L \pmod{2}$ by the
handshaking lemma, prescribing $f(g) = 1$ (odd) and all remaining
vertices of $S$ to have odd parity (or arbitrary parities if all
degrees are odd) automatically enforces~\eqref{eq:many-parity}.

Order $S \setminus \{g\}$ by decreasing numbers of components attached
by their upward contact. Pass to a subsequence along which the
normalised upward-contact counts (divided by $n$, padded by zeros)
converge to limits $\lambda_1 \ge \lambda_2 \ge \dots \ge 0$
($\sum \lambda_i \le 1$), and the normalised upward-contact count at
$g$ converges to a limit $r_{\lim} \ge 0$. Fix a finite initial list of
$J_* \ge 0$ positive limits $\lambda_1, \dots, \lambda_{J_*}$ whose
remaining tail satisfies $\sum_{i > J_*} \lambda_i < \eta / K^2$, and
call these $J_*$ sites \emph{ordinary large vertices}. Discard all
components attached upwards at positive-limit ranks beyond $J_*$
through a slowly growing rank $j(n)$ (so that the sum of absolute
deviations through $j(n)$ tends to $0$), discarding at most
$2 \eta n / K$ vertices and ensuring that every non-large vertex in
$S \setminus \{g\}$ has $o(n)$ surviving upward contacts. Also discard
all components having a downward contact to an ordinary large vertex
(costing $O(K J_*) = O(1)$ vertices). Finally, if $r_{\lim} = 0$,
discard all components attached upwards at $g$ (costing $o(n)$
vertices) and set $R_0=0$. Otherwise let $R_0>0$ count the surviving components
attached upwards at $g$, and note that every such component has order
at least $2$ because $g$ has no leaf neighbours in $T$.

Assign labels to $S$ as follows: set $f(g) = 1$, assign each ordinary
large vertex $j \in \{1, \dots, J_*\}$ a label $s_j = h - d_j$ with
$0 \le d_j \le d_*$ (where $d_*$ is bounded independently of $n$), and
assign all remaining vertices of $S$ labels in
$[h - 200 n / K, h - 100 n / K]$ so that all labels and induced edge
sums on $S$ are pairwise distinct and obey any prescribed parities.
To construct this labelling, first close the set consisting of $g$
and the ordinary large vertices under two-neighbour insertions inside
$S$. Label the resulting bounded forest in parent-first order, rooting
the component of $g$ at $g$ and starting with $f(g)=1$. Place ordinary large
vertices in a bounded interval immediately below $h$ and other vertices
in $[h - 200 n / K, h - 100 n / K]$. Then request remaining vertices of
$S$ one at a time, closing under two-neighbour insertions after each
request. By acyclicity, every new vertex has at most two already
labelled neighbours, forbidding at most $6|S| \le 42 n / K$ choices per
step, and two newly created edge sums at a single step are distinct.

If $g$ is a leaf, exclude its unique neighbour from the candidates.
We still have at least $\rho n / 2$ distinct leaf parents in surviving
components. Partition them into three classes.
\begin{itemize}
\item[(a)] component roots whose upward contact is $g$;
\item[(b)] component roots whose upward contact is an ordinary large
vertex $j \in \{1, \dots, J_*\}$;
\item[(c)] all other leaf parents in surviving components.
\end{itemize}
Select the largest class; in class~(b), pass to a subsequence along
which the proportions of candidates at the $J_*$ large vertices
converge, then discard subclasses of limiting proportion zero. Choose
one leaf child at each retained candidate parent. All chosen leaves
lie outside $S$. Write $W\ge\rho n/8$ for the retained count and, in
class~(b), put $r_j^*=W_j/W$ using the retained counts $W_j$.
We have $r_0^* = 1$ (Regime~(iii) of
\cref{sec:three-part}) in class~(a), $\sum_{j = 1}^{J_*} r_j^* = 1$
with every positive $r_j^*$ bounded below on the subsequence
(Regime~(ii)) in class~(b), and $r_0^* = r_j^* = 0$ (Regime~(i)) in
class~(c).

Let $R_j$ ($1 \le j \le J_*$) count surviving upward contacts at
ordinary large vertex $j$, and set $v_j = 2 R_j / L$ and $r = R_0 / n$.
Counting disjoint component vertices gives $2 R_0 + \sum_{j = 1}^{J_*}
R_j \le n$ (since every component at $g$ has order at least $2$), while
at least $\rho n - |S|-1$ leaf edges have both vertices outside $S$
and so are not upward contacts. Thus $R_0+\sum_{j=1}^{J_*}R_j
\le(1-\rho/2)n$. Averaging and using $2n/L=1+O(1/n)$ yields
\begin{equation}\label{eq:capacity-slack}
  1.5 r + \sum_{j = 1}^{J_*} v_j \le 1 - \rho / 5
\end{equation}
for all sufficiently large $n$.

\paragraph{Step 2: Component distributions, noise, and marking.}

Define an ideal real-valued distribution in $[0, 1]$ on each surviving
component $C$ as follows, sampling children conditionally independently
given their parent's state and ideal coordinate $X$:
\begin{itemize}
\item \emph{Components not attached upwards at $g$:} Start the root in
state $B$ ($X \sim \Unif[0, \tfrac{1}{2}]$). From state $U$
($X \sim \Unif[0, 1]$), set $Y = (1 - X) / 2$ in state $B$. From state
$B$, choose with probability $\tfrac{1}{2}$ each either $Y = X$ in
state $B$, or $Y = 1 - 2 X$ in state $U$. By induction, every non-leaf
has state $B$ with probability at least $\tfrac{1}{2}$, and along every
ordinary edge the child coordinate $Y$ and edge sum $X + Y$ have
combined density $2$ on $[0, 1]$ (from $U$, they occupy
$[0, \tfrac{1}{2}]$ and $[\tfrac{1}{2}, 1]$; from $B$, $Y$ has density
$\tfrac{3}{2}$ on $[0, \tfrac{1}{2}]$ and $\tfrac{1}{2}$ on
$[\tfrac{1}{2}, 1]$, while $X + Y$ has the reverse densities). At a
chosen candidate leaf edge out of state $B$, instead sample
$(X, Y)$ via the hexagon density $P_{\mathrm{hex}}(u, v)$ of
\cref{lem:hexagon}(i) by putting $X = |u - v|$ and $Y = \min(u, v)$
conditional on $X$: the joint density of $(X, Y)$ given state $B$ is
$2 P_{\mathrm{hex}}(Y, Y + X) \ge 8 X$ on $\{0 < X < \tfrac{1}{2},\,
0 < Y < 1 - X\}$, the marginal densities of $Y$ and $X + Y$ are
Lipschitz on $[0, 1]$, and their sum is $2$.

\item \emph{Components attached upwards at $g$:} Give the root $X$ the
marginal law $P$ of \cref{lem:zero-root}. Pick one child of the root
and draw $Y_1$ conditionally on $X$ under Law~$1$ of \cref{lem:zero-root},
putting this child in state $T$ (marginal density $2(1-y)$). Sample all
other children of the root independently from Law~$2$ conditional on
$X$, putting each such child in state $T$ or state $B$ according to its
posterior probability given its label (marginal mixture
$\tfrac{1}{3} T + \tfrac{2}{3} B$). From any vertex in state $T$,
sample each child $Y \sim \Unif[0, 1 - X]$ and remain in state $T$
(joint density $2$ on $\Delta$, marginal $T$ for both $Y$ and
$1 - X - Y$, combined density $2$ for $Y$ and $X + Y$). From states $B$
and $U$, continue by the transitions above (including the hexagon leaf
rule at a chosen leaf from $B$). By \cref{lem:zero-root}(i)--(ii),
the root pair plus its first child edge have combined density $4$ on
$[0, 1]$, every other edge has combined density $2$, and at every non-leaf
below the root the combined probability of states $T$ and $B$ is at
least $\tfrac{1}{2}$.

\item \emph{Forced downward contacts:} Whenever a vertex $v \in C$ has
a downward contact to $S$, force $v$ into state $B$ (so its contact sum
with a label below $h$ stays below $L$): from $B$ or $U$, use the
$B$-outcome of the transition above; from $P$, take
$Y = (1 - F_P(X)) / 2$ (which has law $B$, satisfies $X + Y \le 1$ by
\cref{lem:zero-root}(iv), and has $X + Y$ with density at most
$(49 / 36) / (1 - 49 / 72)$); from $T$, sample $(X, V)$ from the
uniform sum triangle given $X$ and set $Y = V - V^2 / 2$ (which has
law $B$ since $d(v - v^2/2)/dv = 1 - v$, satisfies $Y \le V \le 1 - X$,
and gives $X + Y$ density at most $2$ by integrating over $V$). Every
forced step has bounded densities, and there are at most $|S| \le 7n / K$
forced steps in total (if the Law~$1$ child at a $g$-root is forced,
the root itself retains exact marginal $P$, while we charge both the
root and that child as $O(n / K)$ exceptions for the singleton bound).
\end{itemize}

Given all ideal coordinates on $C$, independently perturb every vertex
coordinate $X$ to the integer label
\[
  Z = \bigl\lfloor L\bigl((1 - 8\tau) X + 3\tau + \xi\bigr) \bigr\rfloor,
  \qquad \xi \sim \Unif[-\tau, \tau].
\]
Every label is in $[1, L]$ and every edge sum (including all upward and
downward contacts, since every vertex contacting $S \setminus \{g\}$ is
in state $B$ and every label in $S$ is at most $h$) lies in $[1, L]$,
with conditional point probability at most $1 / (2 \tau L)$ per vertex.
For roots not contacting $g$, the support of the root label has
diameter at most $(1/2-2\tau)L+1$, less than the minimum upward shift
$h-200n/K$. Thus the two supports are disjoint with combined point
probability at most $2 / ((1 - 8\tau) L)$. For every non-forced
internal edge, before rounding the label density is scaled by
$1 - 8\tau$ and translated by an amount in $[2\tau, 4\tau]$ (or
$[2\tau, 4\tau + 1 / L]$ for the $+1$ edge sum at $g$), while the
mobile edge-sum density is scaled by $1 - 8\tau$ and translated by an
amount in $[4\tau, 8\tau]$. Because every piecewise-affine label
density jumps downward at $\tfrac{1}{2}$ and the balancing edge-sum
density jumps upward no earlier (\cref{lem:zero-root}(v) and the $B, U$
step laws), and the hexagon leaf law is Lipschitz, the smoothed
combined density is at most $2 + O(\tau)$ (and $4 + O(\tau) +
O(1 / (\tau L))$ for Law~$1$ together with the root pair at $g$).
Rounding adds only $O(1 / (\tau^2 L^2))$ per point (conditioning on the
two ideal coordinates, rounding the parent shifts the tested interval
by less than $1 / L$, affecting overlap length only near the two
boundary values). Writing $D_z$ for the unconditioned rounded
probability of $P$ at integer $z$ (zero outside $[1,L]$), \cref{lem:zero-root}(iv)
gives
\begin{equation}\label{eq:Dz-bounds}
  D_z \le \frac{49}{36(1 - 8\tau) L} \quad \forall z,
  \qquad D_z \ge \frac{1}{2 L} \quad \forall z \in I_A.
\end{equation}

For each candidate leaf edge, let $\mu(x,y)$ be the joint probability
of its rounded labels before conditioning the noises. For
$(x,y)\in I_A\times I_B$ with $x+y\in I_C$, the preimages are inside
the sum triangle with parent coordinate $X\in[0.02,0.50]$ for small
$\tau$. At a root with law $P$ the joint density is at least $1/9$.
Otherwise states $T$ and $B$ together have probability at least $1/2$,
with respective density bounds $2$ and $8X\ge0.16$ for the chosen
leaf edge. Hence $\mu(x,y)\ge0.05/L^2$. Let $\nu$ be
the discrete hexagon law of \cref{lem:hexagon}(ii) translated to
$I_A, I_B, I_C$ (uniform marginals on $I_A, I_B, I_C$, maximum atom
$\frac{1}{(2m+1)(m+1)}<10/L^2$). Define the marking probability
at the rounded labels $(x,y)$ by
\[
  \frac{q(2m + 1)}{W}\, \frac{\nu(x, y)}{\mu(x, y)} \in [0, 1]
\]
(zero off support). Under the unconditioned law, the expected number
of marked requests at each eligible integer in each role is exactly $q$.
In a marked
edge, retain the parent label as an $A$-request and omit the marked
leaf and its edge sum.

For the actual draw, keep the ideal coordinates and condition each
fresh noise $\xi$ in parent-first order so that the vertex label,
its incoming sum and any downward contact sum avoid the fixed labels
and sums on $S$. Only then draw the marks independently using the
displayed probabilities at the resulting labels, still with the
unconditioned $\mu$ in the denominator. For fixed ideal coordinates
each noise density is bounded by $1+O(1/(\tau K))$ times its original
density, uniformly in the past. Integrating out earlier draws thus
costs at most the square of this factor for any adjacent pair and
one factor for a single vertex. Multiplication by the marking
probability or its complement preserves the bound, independently of
depth. At any fixed $l$ mobile vertices the joint point probabilities
are $O_{\tau,l}(L^{-l})$.

\paragraph{Step 3: Bundling contacts and raw load bounds.}

Apply the block-sampling model of \cref{prop:contact-sampling} with
block width $D$, ordinary pair probabilities
\begin{align*}
  u_{x, 0} &= R_0(D_x + \tau / L) - q r_0^* \ind_{I_A}(x)
    \quad (\text{omitted if } R_0 = 0), \\
  u_{x, j} &= v_j - q r_j^* \ind_{I_A}(x) \quad (1 \le j \le J_*),
\end{align*}
and upper caps $v_0 = 1.5 r$ (valid since $2 u_{x, 0} \le 2 R_0
(49 / (36(1 - 8\tau) L) + \tau / L) \le 1.5 r$ for small $\tau$ by
\eqref{eq:Dz-bounds}) and $v_j = 2 R_j / L$, which satisfy
$v_0 + \sum_{j = 1}^{J_*} v_j \le 1 - \rho / 5$ by~\eqref{eq:capacity-slack}.
Whenever $R_0 > 0$, $u_{x, 0}$ is bounded below by a positive constant
independent of $n$ (the $\tau / L$ floor ensures this uniformly even in
the tails of $D_x$, while on $I_A$ when $r_0^* = 1$ we have
$R_0 D_x \ge R_0 / (2L) \ge W / (2L) \gg q$), keeping reweighting
amplification factors bounded; similarly $u_{x, j} \ge v_j / 2$ since
$W_j \le R_j$.

Each component labelling with its marks defines a hyperedge of weight
equal to its probability and score equal to the full order of the
component (including any omitted marked leaf). It requests a
deterministic component index token, bundles each upward contact to $g$
or to an ordinary large vertex $j \ge 1$ into a single pair token
(marked or ordinary), and requests all other labels and edge sums
(except omitted marked leaves and sums) as ordinary singletons or
separate $A$-tokens (in Regime~(i)). Discard any hyperedge whose
bundled contact crosses a block boundary, losing total score
$O(K(1+d_*)n/D)$ by the bounded root densities. Also reject any
hyperedge with two requests in the same trial block, including
repeated requests for a single site. The two entries of one bundled
pair count as one request.

Represent a bundle by its starting site. Any two separate numerical
requests in a component have rank~$2$ as affine forms on the mobile
labels unless they form an unbundled contact pair $(x,x+s)$ at a
non-large vertex with label $s$.
For a non-large vertex, the shift $s \in [h - 200 n / K, h - 100 n / K]$
lies strictly between $2D$ and $h - 2D$, so its two sites never share a
trial block. All other same-block pairs satisfy a rank-$2$ system on at
most four mobile vertices, costing $O_\tau(1 / n^2)$ per pair of sites
and hence $o(n)$ total score across all blocks.

Compute the raw token loads before scaling. Every marked bundle or
separate $A$-token has load at most $1 + O(1 / (\tau K))$ times its
availability. Every ordinary large bundle at $(x, x + s_j)$ has load at
most $(1 + O(1 / (\tau K)))(u_{x, j} + O(\tau) v_j)$, and every
ordinary type-$0$ bundle at $(x, x + 1)$ has load at most
$(1 + O(1 / (\tau K))) u_{x, 0}$ (since $R_0 D_x - q r_0^* \ind_{I_A}(x)
\le u_{x, 0} - R_0 \tau / L$). At any ordinary singleton $z \in [1, L]$,
before conditioning on $S$ and before removing marks, the combined
demand from all mobile vertices and edges (excluding bundled roots and
their upward contact sums) is at most
\[
  1 - \sum_{j = 1}^{J_*} v_j - R_0(D_z + D_{z - 1})
  + O(\tau + 1 / K) + o(1),
\]
subtracting $q$ for each eligible $B$ or $C$ role (and for $A$ in
Regime~(i)) omitted or reclassified by marking, and multiplying by
$1 + O(1 / (\tau K))$ for conditioning. Meanwhile,
in~\eqref{eq:singleton-avail}, at every fitting large pair the marked
reservation $q r_j^*$ cancels the subtraction in $u_{x, j}$ (total
$v_j$), and at every fitting type-$0$ pair the marked reservation
$q r_0^*$ cancels the subtraction in $u_{x, 0}$ (total
$R_0(D_x + \tau / L)$), while at non-fitting boundaries the unused
capacity dominates any unpaired $A$-role; hence the singleton
availability probability matches the main terms above up to an additive
loss of at most $2 \tau R_0 / L$ and exceeds $\rho / 10$. Multiplying
all hyperedge weights by $1 - \eta$ therefore makes every raw token
load at most its availability probability.

\paragraph{Step 4: Availability reweighting, trimming, and matching.}

Every pair of distinct tokens has total raw common weight $o(1)$
uniformly: for an index and a numerical token this is $O(1 / n)$; for
two rank-$2$ numerical tokens sum $O(1 / n^2)$ over $O(n)$ positions in
bounded components; and for a parallel unbundled contact pair, the two
sites determine the non-large vertex label $s \in S$ up to finitely
many choices, each having $o(n)$ surviving upward contacts and at most
$1$ downward contact. Every positive availability probability is
bounded below by a constant independent of $n$ on our subsequence.

Draw the trial blocks of \cref{prop:contact-sampling}, and multiply
each surviving hyperedge's weight by the product over its tokens of the
availability indicator divided by its probability. Because tokens of a
hyperedge lie in distinct blocks, expectations are preserved and every
token's conditional expected load given availability is at most $1$.
Resampling any other block changes a token's load by at most a constant
times the total raw weight through that token meeting that block; these
changes have sum $O(1)$ and maximum $o(1)$ by the pair bound and
bounded block size, giving conditional variance $o(1)$ and expected sum
of positive overloads $o(n)$. Trimming each hyperedge weight by
$\prod_{u \in e} \max(1, \text{load}_u)$ loses $o(n)$ expected score,
bringing all loads to at most $1$ while keeping all pair loads $o(1)$.

The expected trimmed score is at least $(1 - O(\eta)) n$ and never
exceeds $n$, so with probability at least $1 / 2$ it is at least
$(1 - O(\eta)) n$. Apply \cref{lem:matching} to the available tokens
(fewer than $4n$ tokens, hyperedge sizes at most $3K < 2R$, scores at
most $K < R$, pair loads $o(1) \le R^{-6R}$) with fixed integer
parameter $R = \lceil 4K + 1 / \eta \rceil$, yielding a matching of
components missing only $O(\eta) n$ vertices in total (including $S$
and all omitted components).

Simultaneously, with probability tending to $1$, the role draw
satisfies \cref{prop:contact-sampling}(i)--(iv), \cref{thm:three-part},
$|A_0|, |B_0|, |C_0| = q(2m + 1) \pm \eta n$, and
$|\sum C_0 - \sum A_0 - \sum B_0| \le \eta n^2$. The signed
discrepancy has mean zero, and bounded differences applies on blocks
of bounded size. Fix an
outcome achieving both the matching and all these simultaneous events.

\paragraph{Step 5: Greedy placement, rebalancing, and exact completion.}

Place every missed component in parent-first order using the lists of
\cref{prop:contact-sampling}(iv), drawing new vertex labels from $B_0$
and new edge sums from $C_0$, and prescribing parities to
enforce~\eqref{eq:many-parity} (if an even-degree component was set
aside in Step~1):
\begin{itemize}
\item if a vertex has an upward contact to $g$ ($f(g) = 1$), it has no
other neighbour in $S$. Assign it a label $y$ of the required parity
in $[0.40 L,0.41 L]\cap B_0$ with $y+1\in C_0$;
\item at every other greedy vertex, its at most two already labelled
neighbours (its mobile parent and possibly one contact in
$S\setminus\{g\}$) have labels in $[0.24 L,0.51 L]$. Assign it a
label $y$ of the required parity in $[0.24 L,0.26 L]\cap B_0$ with
all newly formed sums in $C_0$.
\end{itemize}
Since every missed component has at most as many contacts as vertices,
all fixed sites and greedy placements consume at most $O(\eta) n$
integers in total, while matched components leave $B_0$ and $C_0$
completely untouched.

Let $t$ be the number of matched marked parents (having $t$ pending
leaves). Exactly $2t$ integers in $[1, L]$ remain unoccupied; since
$B_0$ and $C_0$ lost only $O(\eta) n$ elements and $t \le |A_0|$, we
have $t = q(2m + 1) + O(\eta) n$, and only $O(\eta) n$ unoccupied
integers lie outside $B_0 \cup C_0$. Absorb each such surplus integer
$z$ using a fresh pending parent $x \in A_0$ via
\cref{prop:contact-sampling}(i)--(ii) (noting $1, s_1, \dots, s_{J_*}$
are already occupied by $S$): assign $z$ as the pending leaf if
$z \le 0.6 L$ (with sum $x + z \in C_0$), or realise $z$ as the edge
sum if $z > 0.6 L$ (with leaf $z - x \in B_0$). Each list loses at most
$O(\eta) n \ll \Omega_q(L)$ options.

Let $A$ be the set of remaining pending parent labels, and let
$B \subseteq B_0$ and $C \subseteq C_0$ be the remaining unused
elements of $B_0$ and $C_0$. Each differs from its initial pool in
$O(\eta) n$ elements, and $|B| + |C| = 2 |A|$. Moving at most
$O(\eta) n$ elements inside the overlap $[0.40 L, 0.56 L]$ between $B$
and $C$ equalises their sizes to $|A| = |B| = |C|$. Consider the sum
discrepancy
\[
  E = \sum_{z \in C} z - \sum_{x \in A} x - \sum_{y \in B} y.
\]
We have $|E| = O(\eta) n^2$. Moreover, $E$ is even: the sum of all
already occupied integers plus $\sum_{x \in A} x$ equals
$\sum_{v \text{ assigned}} (1 + \deg_T(v)) f(v)$, while every pending
leaf has $1 + \deg_T(v) = 2 \equiv 0 \pmod{2}$; subtracting from
$\sum_{x = 1}^{L} x = n L$ and applying~\eqref{eq:many-parity} gives
\begin{align*}
  \sum_{r \in B \cup C} r - \sum_{x \in A} x &\equiv 0 \pmod{2}, \\
  E = \Bigl(\sum_{r \in B \cup C} r - \sum_{x \in A} x\Bigr)
      - 2 \sum_{y \in B} y &\equiv 0 \pmod{2}.
\end{align*}
Decompose $E / 2$ into $O(\eta) n$ nonzero signed increments of
magnitude at most $\lfloor 0.05 L \rfloor$, and for each increment $h'$
pick a fresh pair $(x, y) \in B \times C$ in $[0.40 L, 0.56 L]$ with
$y - x = h'$ from \cref{prop:contact-sampling}(iii) and swap their
roles between $B$ and $C$, changing $E$ by $-2 h'$. This achieves
$\sum A + \sum B = \sum C$ with at most $O(\eta) n < N / F$ edits per
pool (by choice of $\eta$) and $B \cap \{1, s_1, \dots, s_{J_*}\} =
\varnothing$. Applying \cref{thm:three-part} assigns all remaining
pending leaves and yields an SSA labelling of $T$ with $f(g) = 1$, a
contradiction.
\end{proof}

\begingroup
\setlength{\bibsep}{0pt}
\raggedright
\Needspace{14\baselineskip}

\endgroup

\end{document}